\newcommand{\PaperAuthors}{Zikang Dong}
\newcommand{\PaperAffiliations}{School of Mathematical Sciences, Soochow University, Suzhou, China}
\newcommand{\PaperEmail}{zikangdong@gmail.com}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage[margin=26mm,top=26mm,bottom=26mm,headheight=23pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,graphicx,xcolor,fancyhdr}
\usepackage[font=small,labelfont=bf,hypcap=false]{caption}
\usepackage{eso-pic,zref-savepos,etoolbox}
\definecolor{Navy}{HTML}{163B61}
\definecolor{Teal}{HTML}{006E66}
\definecolor{Rust}{HTML}{A3451B}
\definecolor{head}{HTML}{395B76}
\definecolor{link}{HTML}{00665F}
\definecolor{AquaTint}{HTML}{EDF8F6}
\definecolor{BlueTint}{HTML}{EFF5FA}
\definecolor{Hairline}{HTML}{A2C7C9}
\makeatletter
\patchcmd{\section}{\bfseries}{\bfseries\color{Navy}}{}{}
\patchcmd{\subsection}{\bfseries}{\bfseries\color{Teal}}{}{}
\renewcommand{\@seccntformat}[1]{\textcolor{Rust}{\csname the#1\endcsname}\quad}
\zref@addprop{savepos}{page}
\newcommand{\ResultPanel}[4]{%
  \ifnum\zref@extractdefault{#1-start}{page}{0}=\value{page}\relax
    \ifnum\zref@extractdefault{#1-end}{page}{0}=\value{page}\relax
      \begingroup
      \dimen@=\dimexpr\zposy{#1-start}sp-\zposy{#1-end}sp+19pt\relax
      \ifdim\dimen@>0pt
        \edef\PanelHeight{\the\dimen@}%
        \edef\PanelWidth{\the\dimexpr\textwidth+2\dimexpr#4\relax\relax}%
        \edef\PanelLeft{\the\dimexpr1in+\hoffset+\oddsidemargin-#4\relax}%
        \edef\PanelBase{\the\dimexpr\zposy{#1-end}sp-6.7pt\relax}%
        \put(\LenToUnit{\PanelLeft},\LenToUnit{\PanelBase}){%
          \rlap{\color{#2}\rule{\PanelWidth}{\PanelHeight}}%
          {\color{#3}\rule{2.1pt}{\PanelHeight}}}%
      \fi
      \endgroup
    \fi
  \fi}
\makeatother
\AddToShipoutPictureBG{\AtPageLowerLeft{%
  \ResultPanel{summary}{BlueTint}{Navy}{-18pt}%
  \ResultPanel{main-result}{AquaTint}{Teal}{9pt}%
  \ResultPanel{stability}{BlueTint}{Navy}{9pt}%
  \ResultPanel{sharpness}{BlueTint}{Navy}{9pt}%
  \ResultPanel{interval-sharp}{BlueTint}{Navy}{9pt}}}

\newtheoremstyle{result}{}{}{\itshape}{}{\bfseries\color{Teal}}{.}{5pt plus 1pt minus 1pt}{}
\newtheoremstyle{auxiliary}{}{}{\itshape}{}{\bfseries\color{Navy}}{.}{5pt plus 1pt minus 1pt}{}
\newtagform{numeric}{\color{head}(}{)}
\usetagform{numeric}

\newcommand{\proofstep}[1]{\textcolor{Rust}{\emph{#1}}}
\newcommand{\resultink}{\color{Navy}}
\newcommand{\typeaccent}[1]{\textcolor{Teal}{\textit{#1}}}
\newcommand{\runningrule}{%
  \hbox to\headwidth{\color{Teal}\rule{.125\headwidth}{.85pt}%
  \color{Hairline}\leaders\hrule height .5pt\hfill}\vskip-.85pt}
\usepackage[colorlinks,linkcolor=link,citecolor=Rust,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A generalized Dickman profile for large cubic character sums},
 pdfsubject={Analytic number theory. Research manuscript},pdfauthor={\PaperAuthors}}
\renewcommand{\subsectionmark}[1]{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\theoremstyle{auxiliary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{result}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Arg}{Arg}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\meas}{meas}
\newcommand{\ph}{\varphi}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cC}{\mathcal C}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\eps}{\varepsilon}
\newcommand{\epsy}{\varepsilon_y}
\newcommand{\1}{\mathbf 1}
\newcommand{\xbf}{\overline{\xi}}
\newcommand{\ab}[1]{\left|#1\right|}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.25em #1}}
\newcommand{\sm}[2]{\sum_{\substack{n\le #1\\P^+(n)\le #2}}}

\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\renewcommand{\abstractname}{\color{Teal}Abstract}
\renewcommand{\proofname}{\textcolor{Rust}{Proof}}
\begin{center}
{\LARGE\bfseries\color{Navy}A generalized Dickman profile for large\\[4pt] \textcolor{Teal}{cubic character sums}\par}
\vspace{8pt}
{\large\color{Navy}\PaperAuthors\par}
\vspace{3pt}
{\small\PaperAffiliations\par}
\vspace{1pt}
{\small\href{mailto:\PaperEmail}{\PaperEmail}\par}
\end{center}
\begin{abstract}
\leavevmode\zsavepos{summary-start}%
Let $\chi$ range over primitive cubic characters of conductor $q\le Q$ with
$3\nmid q$. We study their partial sums when the normalized maximum exceeds
a growing threshold in the range of Dong and Wang. For almost all characters
in this tail, one odd primitive character governs the complex profile on all
rational arcs. The profile involves the generalized Dickman distribution
of parameter $3\sqrt3/(2\pi)$. We bound differences of truncated logarithmic
sums by the Dickman mass between their cutoffs. If $y$ is the smoothness bound
and $h$ is the order of the cube of the auxiliary character, the error
is $O((\log y)^{-1/12}+h^{-2})$. We show that the term $h^{-2}$ is necessary.
Near equality at one cutoff gives stability at every cutoff, with sharp
powers of the deficit for both the complex ratio and its modulus.
We also locate all maximizing points,
determine their common denominator, relate the maximum to an unshifted
$L$-value and estimate the size of fixed superlevel sets.\zsavepos{summary-end}
\end{abstract}

\noindent{\small\typeaccent{2020 Mathematics Subject Classification.}
Primary 11L40. Secondary 11L26, 11M20, 11N37.\par}
\noindent{\small\typeaccent{Keywords.} Cubic Dirichlet characters, character sums, smooth numbers,
generalized Dickman distribution.\par}

\section{Introduction and main results}\label{sec:intro}

Let $\F_3(Q)$ be the set of primitive Dirichlet characters $\chi$ of exact
order three and conductor $q\le Q$ with $(q,3)=1$. For $0\le\alpha\le1$, put
\[
 S_\chi(\alpha)=\frac1{\sqrt q}\sum_{1\le n\le q\alpha}\chi(n),\qquad
 M(\chi)=\max_{0\le\alpha\le1}|S_\chi(\alpha)|.
\]
Write $\T_Q(V)=\{\chi\in\F_3(Q):M(\chi)>V\}$ and define
\begin{equation}\label{eq:tail}
 \Phi_Q(V)=\frac{\#\T_Q(V)}{\#\F_3(Q)},\qquad
 R=\log(1/\Phi_Q(V)),\qquad D=D_Q(V)=\log R.
\end{equation}
The last two quantities are used when $0<\Phi_Q(V)<1$, as holds
eventually by Lemma~\ref{lem:cal}. All logarithms are natural,
$\log_j$ denotes the $j$-fold iterated logarithm, and $\ell=\log V$. Set
\[
 \beta=\frac{3\sqrt3}{2\pi},\qquad \delta=1-\beta,\qquad
 c_3=\frac{\ee^{\gamma-1/4}}{\pi}
      \left(\frac{9}{4\pi\sin(\pi/3)}\right)^{1/4},
\]
where $\gamma$ is Euler's constant. We let $Q\to\infty$. For fixed
$0<\eps<c_3$, the explicit range of our results is
\begin{equation}\label{eq:range}
 V\longrightarrow\infty,\qquad
 V\le(c_3-\eps)\frac{(\log_2 Q)^\beta(\log_5 Q)^\delta}{(\log_3 Q)^{1/4}}.
\end{equation}

We measure the error using the function
\begin{equation}\label{eq:calerr}\resultink
 \Delta(V)=\frac{\log_2\ell}{\ell}
          =\frac{\log_3 V}{\log V}
 \qquad(\ell=\log V).
\end{equation}
The rate is explicit, although the implied constants and the
lower thresholds need not be effective.

Lamzouri and Nath \cite[Theorems 1.1 and 1.4]{LN}
proved that $D=V^{1/\beta}(\log V)^{1/(4\beta)+o(1)}$ in a shorter range. For most characters
in the upper tail they placed a maximizing point near a fraction with
denominator $(\log V)^{1/2+O(\eps_0)}$ in the range \eqref{eq:LNrange}.
For $Q<q\le2Q$, Dong and Wang \cite[Theorems 1 and 3, Corollary 1]{DW}
obtained the range \eqref{eq:range} and identified a finite maximum
of Euler products that determines the upper tail.
Here we ask how the partial sum $S_\chi$ varies near its large values.
The answer involves a single distribution function and arithmetic factors
attached to the rational points.

\subsection{The profile}
For $\theta>0$ let $F_\theta$ denote the distribution function on
$[0,\infty)$ characterized by
\begin{equation}\label{eq:lap}
 \int_{[0,\infty)}\ee^{-su}\,\dd F_\theta(u)
 =\exp\left(\theta\int_0^1\frac{\ee^{-sv}-1}{v}\,\dd v\right)
 \qquad(s\ge0).
\end{equation}
Extend $F_\theta$ by zero to the negative half-line and put $F_\theta(\infty)=1$.
This is the generalized Dickman law. Section~\ref{sec:stability} recalls its
basic properties.

Uniformity below means that the assertions hold along every sequence in
the stated range with the indicated fixed parameters. Put $J=\lfloor D^6\rfloor$.
For each $\alpha\in[0,1]$ choose any reduced fraction
$a/r$ satisfying
\begin{equation}\label{eq:dir}
 1\le r\le J,\qquad |r\alpha-a|\le J^{-1},\qquad
 T=T(\alpha,a/r)=\min\{q,|r\alpha-a|^{-1}\}.
\end{equation}
Dirichlet's approximation theorem guarantees such a fraction. We use $T=q$
at the centre. Write $e(t)=\exp(2\pi\ii t)$ and
$\tau(\psi)=\sum_{a\bmod d}\psi(a)e(a/d)$ for a character modulo $d$.

Given an odd primitive character $\xi$ of conductor $m$, write
\begin{equation}\label{eq:notation}
 f=\chi\xbf,\qquad h=\ord(\xi^3),\qquad \rho=\max\{1,|1-f(2)|\}.
\end{equation}
The multiplicative function $C=C_{\chi,\xi}$ has $C(1)=1$ and, for $k\ge1$,
\begin{equation}\label{eq:local}
 C(p^k)=
 \begin{cases}
 \chi(p)^k/p^k,&p\mid m,\\[2pt]
 \displaystyle\frac{\chi(p)^{k-1}(\chi(p)-\xi(p))}{p^{k-1}(p-1)},&p\nmid m .
 \end{cases}
\end{equation}
Here $\chi(p)^0=1$ even at a zero of $\chi$. These are the local factors
in the proof of \cite[Proposition 7]{DW}. In particular, $|C(l)|\le\rho$.

\begin{theorem}[Generalized Dickman profile]\label{th:main}
\leavevmode\zsavepos{main-result-start}%
In \eqref{eq:range} we have $D\to\infty$. For each threshold there is a subset
$\T_Q^*(V)\subseteq\T_Q(V)$ with
\begin{equation}\label{eq:except}
 \frac{\#(\T_Q(V)\setminus\T_Q^*(V))}{\#\T_Q(V)}
 \ll \exp(-c_{\rm exc}RD^2)
\end{equation}
for some $c_{\rm exc}>0$. For each $\chi\in\T_Q^*(V)$ we have
$M(\chi)/V=1+O(\Delta(V))$.
There exist an odd primitive character $\xi\bmod m$ and a unit complex
number $\omega_\chi$, both independent of $\alpha$ but allowed to depend
on $Q,V,\chi$. Among primitive characters of conductor at most $J$, the
character $\xi$ is uniquely specified by
\begin{equation}\label{eq:intrinsic}
 \Rea\sum_{p\le R}\frac{\chi(p)\overline{\xi(p)}}p
       \ge \frac45\log_2 R .
\end{equation}
Its order parameter $h$ and conductor $m$ satisfy
\begin{equation}\label{eq:hmain}
 \sqrt{\ell/\log_2\ell}\ll h\le m\ll
 \sqrt{\ell}\left(\frac{\log\ell}{\log_2\ell}\right)^{2\delta}.
\end{equation}
For every $\alpha\in[0,1]$ and every choice in \eqref{eq:dir} with $m\mid r$,
\begin{subequations}\label{eq:main}
\begingroup\resultink
\begin{align}
 \frac{S_\chi(\alpha)}{M(\chi)}
 &=\omega_\chi\,\xi(a)\,\frac{\overline{C(r/m)}}{\rho}\,
   F_\beta\!\left(\frac{\log T}{D}\right)+O(\sqrt{\Delta(V)}),
   \label{eq:complex}\\[2pt]
 \frac{|S_\chi(\alpha)|}{M(\chi)}
 &=\frac{|C(r/m)|}{\rho}\,
   F_\beta\!\left(\frac{\log T}{D}\right)+O(\Delta(V)).
   \label{eq:modulus}
\end{align}
\endgroup
\end{subequations}
If $m\nmid r$, then $|S_\chi(\alpha)|/M(\chi)\ll\Delta(V)$.
All estimates are uniform in the retained characters, the points and
the approximating fractions.\zsavepos{main-result-end}
\end{theorem}

The errors in \eqref{eq:main} are additive. At a reduced centre $0<a/r<1$ with $r\le J$,
$m\mid r$ and $|C(r/m)|=\rho$, the relative height at
$(a\pm\ee^{-uD})/r$ is $F_\beta(u)+O(\Delta(V))$ for fixed $u>0$.
Indeed $\ee^{-uD}<1/J$ eventually and $\log q/D\to\infty$ on the
retained set. Corollary~\ref{cor:L} specifies the phase.
We also prove the theorem for $V\to\infty$ with $V\le(1-\eta)\cP(Q)$,
where $0<\eta<1$ is fixed and $\cP$ is defined in \eqref{eq:P}.

\subsection{Consequences}
All three corollaries concern $\chi\in\T_Q^*(V)$ and use the same $\xi$
as Theorem~\ref{th:main}.

\begin{corollary}[The maximizing denominator]\label{cor:den}
Let $B=\exp(V/\log V)$. For each $\alpha_*$ with
$|S_\chi(\alpha_*)|=M(\chi)$, there is a unique reduced fraction $a/b$
satisfying $b\le B$ and $|b\alpha_*-a|\le B^{-1}$. Its denominator is
\begin{equation}\label{eq:den}\resultink
 b=\begin{cases}
 2m,&2\nmid m\ \text{and}\ |1-f(2)|>1,\\
 m,&\text{otherwise}.
 \end{cases}
\end{equation}
Put $c_*=1+\log\beta$. For all sufficiently large $Q$, uniformly in
$\chi$ and in the maximizing point $\alpha_*$, we have
\begin{equation}\label{eq:location}\resultink
 |b\alpha_*-a|\le
 \exp\!\left(-D\,\frac{\log_2 V}{\log_3 V-c_*}\right).
\end{equation}
The same bound holds with $c_*$ replaced by any $0<c\le c_*$.
\end{corollary}

\begin{corollary}[An unshifted special value]\label{cor:L}
Let $\chi\xbf$ denote the pointwise product modulo
$\operatorname{lcm}(q,m)$ and form its $L$-function at this modulus,
even if the product is imprimitive. Then
\begin{equation}\label{eq:L}\resultink
 M(\chi)=\bigl(1+O(\Delta(V))\bigr)\frac{\rho\sqrt m}{\pi\ph(m)}\,|L(1,\chi\xbf)|.
\end{equation}
One may take
\[
 \omega_\chi=\ii\,\frac{\tau(\chi)}{\sqrt q}
 \frac{\overline{\tau(\xi)}}{\sqrt m}
 \frac{\overline{L(1,\chi\xbf)}}{|L(1,\chi\xbf)|}.
\]
\end{corollary}

\begin{corollary}[Size of a superlevel set]\label{cor:width}
For fixed $0<c_0<1$, let $u_0=F_\beta^{-1}(c_0)$ and
$E_\chi(c_0)=\{\alpha\in[0,1]: |S_\chi(\alpha)|>c_0M(\chi)\}$.
With $\meas$ denoting Lebesgue measure, we have
\begin{equation}\label{eq:width}\resultink
 \log\meas E_\chi(c_0)=-u_0D+O_{c_0}\!\left(D\Delta(V)\right).
\end{equation}
\end{corollary}

\subsection{Relation to earlier work}\label{sec:comparison}

Bober, Goldmakher, Granville and Koukoulopoulos
\cite[Theorem 2.3(3)]{BGGK} and Dong, Wang and Zhang
\cite[Theorem 1.4]{DWZ} obtained ordinary Dickman profiles for even characters
modulo a prime and for even quadratic characters, respectively. In the cubic family
the auxiliary conductor grows, and the mean projection onto the nearest
cube root of unity is $\beta$. This changes the intensity of the limiting
Poisson process. The probabilistic law in \eqref{eq:lap} is classical
\cite{Pinsky,BM}.

Throughout, references to \cite{DW} use the PDF of version 2. Their
$M(\chi)/\sqrt q$ equals our $M(\chi)$. The following distinctions
are useful for the proof.
\begin{itemize}
\item \proofstep{The truncated sum.} Proposition 6 of \cite{DW} bounds its
modulus by an Euler product, uniformly in one cutoff, when $h>\log_3 y$.
We use their prime intervals and rotation estimate. After (19), they
drop the constraint on the product of the primes. We retain it on
two nested regions and estimate the difference of the corresponding
sums. A signed tail estimate lets the splitting point depend on $h$.
We then attach unit complex marks to Poisson points. Comparing
configurations that differ by one point within the same interval
removes a loss of order $h^{-2}\log h$ from the rotation estimate.
Proposition~\ref{prop:stab} gives stability however slowly $h\to\infty$.
Propositions~\ref{prop:sharp} and~\ref{prop:interval-sharp} show,
respectively, that the two powers of the deficit and the dependence
on $h$ in the interval estimate are sharp even for primitive cubic characters.
\item \proofstep{The rational arcs.} The local coefficients \eqref{eq:local},
the factor $\rho$ and the estimate for the other characters are in the
proof of \cite[Proposition 7]{DW}. Related formulas occur in
\cite[Lemma 6.5]{GS}, \cite[Proposition 2.1]{GM} and
\cite[Corollary 7.1]{GL}. We apply this reduction simultaneously on all
arcs and resolve the strict choice of denominator. The Fej\'er argument in
\cite[Section 10]{DW} already gives the lower inequality corresponding
to \eqref{eq:L} by passage to the limit at fixed characters.
Section~\ref{sec:projection} proves asymptotic equality on our retained set.
\item \proofstep{The distribution.} The threshold range and the implicit
dyadic tail formula are due to \cite{DW}. Lemma~\ref{lem:cal} gives a
quantitative refinement for $q\le Q$,
\[
 \cP(1/\Phi_Q(V))=V\bigl(1+O(\Delta(V))\bigr).
\]
We combine the local prescriptions of \cite[Proposition 14 and Section 10]{DW}
with uniform truncation and Proposition~\ref{prop:stab}. The comparison
after Lemma~\ref{lem:population} explains where an extra factor of
$\log_2 V$ would enter if we simply tracked the errors in the proof of
\cite[Proposition 6]{DW}. We assume no rate in \cite[(45)]{DW}.
Appendix~\ref{sec:inverse} gives a finite inverse for $D$.
\end{itemize}
We use \cite[Proposition 11]{DW} for the exceptional set. Proposition~7
of that paper bounds the maximum. In Section~\ref{sec:arcs} we adapt
its proof at each point, keeping the phase and a common twist.
In the shorter range of \cite[Theorem 1.4]{LN}, \eqref{eq:except}
is weaker than their exceptional proportion. Section~\ref{sec:strong}
recovers that proportion for the denominator by a separate argument.
Only Section~\ref{sec:grh} assumes GRH.

\section{A stability theorem for logarithmic sums}\label{sec:stability}
\subsection{Local products and the projection}

For $|v|=1$ and any prime $p$ put
\[
 A_p(z)=
 \begin{cases}\max\{1,|1-z|\},&p=2,\\1,&p>2,\end{cases}
 \qquad
 U_p(v)=\max_{\zeta^3=1}\frac{A_p(\zeta\bar v)}{|1-\zeta\bar v/p|}.
\]
Following \cite[Section 2]{DW}, let
\begin{equation}\label{eq:EK}
 E_\xi(y)=\prod_{\substack{p\le y\\p\nmid m}}U_p(\xi(p)),
 \qquad K_\xi(y)=\frac{\sqrt m}{\pi\ph(m)}E_\xi(y).
\end{equation}
Write $P^+(n)$ for the largest prime factor, with $P^+(1)=1$. We use
\[
 H_f(T;y)=\sm{T}{y}\frac{f(n)}n,\qquad
 G_f(y)=\prod_{p\le y}(1-f(p)/p)^{-1}=H_f(\infty;y).
\]
The last series converges absolutely for fixed $y$. Throughout this section
$\xi$ is primitive and odd, and we may take $f=\chi\xbf$ with $\chi$ any
completely multiplicative function with $\chi(1)=1$ taking values in $\{0\}\cup\mu_3$,
where $\mu_k$ is the group of $k$th roots of unity. We retain
\eqref{eq:notation}. Since $\xi^3(-1)=-1$, $h$ is even.
For $y\ge2$ we have
\begin{equation}\label{eq:localbound}
 1\le U_p(v)\le(1-1/p)^{-1},\qquad \rho |G_f(y)|\le E_\xi(y).
\end{equation}
Indeed, one of the three rotations has real part at least $1/2$, and
$|1-z|\le |2-z|$ for $|z|\le1$. The product bound follows prime by
prime, including the cases $\chi(p)=0$ and $p\mid m$.

Define $P(v)=\cos(\Arg(v)/3)$ for $|v|=1$ using $-\pi<\Arg(v)\le\pi$.
The maximum of $\Rea(\zeta\bar v)$ over $\zeta\in\mu_3$ is $P(v^3)$.
For $p>2$ and $p\nmid m$,
\begin{equation}\label{eq:project}
 \log U_p(\xi(p))=P(\xi(p)^3)/p+O(p^{-2}).
\end{equation}
We recall the elementary computation in \cite[Section 2]{DW}. Integration
on the circle gives the absolutely convergent series
\[
 P(v)=\sum_{j\in\mathbb Z}\widehat P(j)v^j,\qquad
 \widehat P(0)=\beta,\qquad
 \widehat P(j)=\frac{(-1)^{j+1}\beta}{9j^2-1}\quad(j\ne0).
\]
Averaging retains the multiples of $h$. On any rotation of $\mu_h$ the
average is $\beta+O(h^{-2})$. For the unrotated group, denote the
average by $\widetilde a_h$. Summing a geometric progression gives
\begin{equation}\label{eq:ah}
 \widetilde a_h=\frac1h\sum_{v\in\mu_h}P(v)
 =\beta\frac{\pi/(3h)}{\tan(\pi/(3h))}
 =\beta-\frac{\kappa}{h^2}+O(h^{-4}),\qquad
 \kappa=\frac{\beta\pi^2}{27}=\frac{\pi\sin(\pi/3)}9.
\end{equation}
Since all the nonzero multiples of $h$ have negative coefficients,
$\widetilde a_h\le\beta-\kappa/h^2$, by summing $1/(9j^2)$ over those multiples.

For $v\ge u\to\infty$, $m\le(\log u)^{16}$ and $|\omega|=1$, we will use
\begin{equation}\label{eq:sw}
 \sum_{u<p\le v}\frac{P(\omega\xi(p)^3)}p
 =\left(\frac1h\sum_{z\in\mu_h}P(\omega z)\right)
     \log\frac{\log v}{\log u}+O((\log u)^{-3}).
\end{equation}
Eventually $u>m$. As in \cite[(14)]{DW}, for each $\nu=\xi^{3j}$
nonprincipal modulo $m$, Siegel--Walfisz gives
$\sum_{p\le t}\nu(p)\ll t/(\log t)^5$ for every $t\ge u$. One takes
the saving in each progression large enough to absorb $m\le(\log t)^{16}$.
Partial summation gives a total $O((\log u)^{-4})$ on $(u,v]$ with
weight $1/p$, even as $v\to\infty$. The prime number theorem with
the same logarithmic saving evaluates the principal contribution.
Absolute summability makes the error independent of the rotation,
the endpoints and $h$. In particular, we may take $u$ below the
lower endpoint used in \cite[(15)]{DW} whenever $m\le(\log u)^{16}$.
Combining \eqref{eq:sw} with \eqref{eq:project} gives
\begin{equation}\label{eq:ratio}
 \frac{E_\xi(v)}{E_\xi(u)}
 =\left(\frac{\log v}{\log u}\right)^{\widetilde a_h}
  (1+O((\log u)^{-3})).
\end{equation}
\subsection{A uniform bound for prefixes}
We need the coarse inequality of \cite[Lemma 5]{DW} at a scale
which can be much smaller than $y$. Uniformly for $T\ge1$ and $t\ge3$,
\begin{equation}\label{eq:coarse}
 |H_f(T;t)|\ll \sup_{2\le u\le t}
 \exp\left(\Rea\sum_{p\le u}\frac{f(p)}p\right)\ll E_\xi(t).
\end{equation}
The last step follows from \eqref{eq:localbound} and the bounded contribution
of higher prime powers. The supremum in the first inequality is
important. A bound using only the endpoint fails in general
\cite[Theorem 1.2]{MG}, even with $t=T$ in the general completely
multiplicative case. No condition on $h$ occurs in \eqref{eq:coarse}.

\begin{proof}[\color{Rust}Proof of the first inequality in \eqref{eq:coarse}]
We give a direct proof using Plancherel, retaining the Euler product
estimate of \cite[Lemma 5]{DW}. Their proof uses the mean-value
inequality of \cite[Theorem 6.1, arXiv version]{LM}.
Write $a(n)=f(n)\1_{P^+(n)\le t}$,
$S(v)=\sum_{n\le \exp v}a(n)/n$ for $v\ge0$, and
$B=\sup_{2\le u\le t}\exp(\Rea\sum_{p\le u} f(p)/p)\ge\ee^{-1/2}$.
For $s=\sigma+\ii\tau$, $0<\sigma\le1$, put
\[
 F(s)=\sum_{n\ge1}\frac{a(n)}{n^{1+s}},\qquad
 g(s)=-\frac{F'(s)}{F(s)}
     =\sum_{n\ge1}\frac{\Lambda(n)a(n)}{n^{1+s}},
\]
where $\Lambda$ is the von Mangoldt function. We have
\[
 \left|\frac{F(s)}s\right|\ll\frac{B}{\sigma\sqrt{1+\tau^2}}.
\]
For $|\tau|>1$ this follows from $|F(s)|\le\zeta(1+\sigma)$.
Otherwise take $d=\min(\log t,1/\max(\sigma,|\tau|))\ge1$.
In the Euler logarithm up to $\exp d$, replacing $p^{-s}$ by $1$
in the linear terms costs $O(|s|d)=O(1)$. Higher powers cost $O(1)$.
This proves the bound if $d=\log t$. If $d<\log t$, the remaining
linear terms have absolute sum at most $\log(1/(d\sigma))+O(1)$
by Mertens' theorem up to $\exp(1/\sigma)$ and partial summation
thereafter. Now $d|s|\ge1$, which gives the same bound.

With $\int_{\mathbb R}\ee^{\ii\tau x}\dd\tau/(1+\tau^2)
=\pi\ee^{-|x|}$, absolute convergence gives
\[
 \int_{\mathbb R}\frac{|g(\sigma+\ii\tau)|^2}{1+\tau^2}\,\dd\tau
 \ll\sum_{b\ge1}\frac{\Lambda(b)}{b^{2+\sigma}}
         \sum_{j\le b}\frac{\Lambda(j)}{j^\sigma}
 \ll\frac1\sigma .
\]
Here we used $\sum_{j\le b}\Lambda(j)\ll b$ and partial summation.
Differentiating the Laplace transform $F(s)/s$ of $S$ and applying
Plancherel on $\Rea s=\sigma$ yields
\[
 \int_0^\infty v^2|S(v)|^2\ee^{-2\sigma v}\,\dd v
 =\frac1{2\pi}\int_{\mathbb R}
 \left|\frac{F(s)}s\right|^2\left|\frac1s+g(s)\right|^2\,\dd\tau
 \ll \frac{B^2}{\sigma^3},
\]
since $\int_{\mathbb R}|s|^{-2}\dd\tau=\pi/\sigma$. For $w\ge1$
take $\sigma=1/w$ and apply Cauchy--Schwarz on $[w/2,w]$.
This gives $\int_{w/2}^w|S(v)|\dd v\ll Bw$. Summing over dyadic
intervals and treating $0\le v\le1$ trivially gives
$\int_0^w|S(v)|\dd v\ll Bw$.

Finally $\log n=\sum_{d\mid n}\Lambda(d)$ gives the exact identity
\[
 wS(w)=\int_0^w S(v)\,\dd v+
 \sum_{d\le\exp w}\frac{\Lambda(d)a(d)}d S(w-\log d).
\]
Group the terms by $k\le w-\log d<k+1$ for integers $k\ge0$.
The weight $\sum\Lambda(d)/d$ per group is bounded, and
$\sup_{[k,k+1]}|S|\le\int_k^{k+1}|S(v)|\dd v+O(1)$ by the bounded
harmonic mass in that interval of logarithms. Applying the integral
bound up to $w+1$ covers the last group. Thus $S(w)\ll B$ for $w\ge1$,
and smaller $w\ge0$ are immediate.
\end{proof}

\subsection{The limiting law}\label{sec:law}
Let $\mathcal N$ be a Poisson point process of intensity $\beta\,\dd v/v$
on $(0,1]$, and let $X$ be the sum of its points. Since $\E X=\beta$,
the sum is finite almost surely. Applying the Poisson exponential formula
first on $[a,1]$ and then letting $a\downarrow0$ gives \eqref{eq:lap} with
$\theta=\beta$. Write $\mu$ for the law of $X$ and $L(s)$ for its Laplace
transform. Differentiation gives
\[
 -L'(s)=\beta L(s)\int_0^1\ee^{-sv}\,\dd v.
\]
Uniqueness of Laplace transforms of finite measures identifies
$u\,\mu(\dd u)$ with $\beta$ times the convolution of $\mu$ with Lebesgue
measure on $[0,1]$. Since $L(s)\to0$ as $s\to\infty$, there is no atom at
zero. The convolution is absolutely continuous, so $\mu$ has no atoms
on $(0,\infty)$ either. Its density there agrees almost everywhere
with $\beta(F_\beta(u)-F_\beta(u-1))/u$, now a continuous function.
Hence $F_\beta$ is continuously differentiable on $(0,\infty)$, and
\begin{equation}\label{eq:delay}
 u F_\beta'(u)=\beta\bigl(F_\beta(u)-F_\beta(u-1)\bigr),\qquad
 F_\beta(u)=\frac{\ee^{-\gamma\beta}}{\Gamma(1+\beta)}u^\beta
 \quad(0\le u\le1).
\end{equation}
For the second formula, solve the equation on $(0,1]$ and compare the
transform of this first piece with
$L(s)\sim\ee^{-\gamma\beta}s^{-\beta}$, which follows from
$\int_0^s(1-\ee^{-v})\,\dd v/v=\log s+\gamma+o(1)$.
If the density is positive on $(0,k)$ then every $u\in[k,k+1)$ has
$\mu((u-1,u))>0$. Equation~\eqref{eq:delay} proves positivity there,
so induction gives strict increase of $F_\beta$ and $F_\beta(u)<1$ at
every finite $u$. Also $0\le uF_\beta'(u)\le\beta$, giving
$|F_\beta(u)-F_\beta(v)|\le\beta|\log(u/v)|$ for positive $u,v$.
The first piece and the bounded density for $u\ge1$ give
\begin{equation}\label{eq:holder}
 \sup_{u\in\mathbb R}\bigl(F_\beta(u+t)-F_\beta(u)\bigr)\ll t^\beta
 \qquad(0<t\le1).
\end{equation}

\IfFileExists{profile.pdf}{%
\par\smallskip
\noindent\begin{minipage}{\linewidth}\centering
\includegraphics[width=.68\linewidth]{profile.pdf}
\captionof{figure}{Relative height $F_\beta(u)$ for $u=\log T/D$, computed from \eqref{eq:delay}.}
\label{fig:profile}
\end{minipage}\par}{}

\subsection{A bound for both parts of the sum}

\begin{proposition}[Stability at a variable cutoff]\label{prop:stab}
\leavevmode\zsavepos{stability-start}%
Let $y$ be sufficiently large. Let $\xi$ be odd and primitive of conductor
$m\le(\log y)^7$ and set $h=\ord(\xi^3)$. Take $f=\chi\xbf$ as in
Section~2.1, allowing any normalized completely multiplicative $\chi$
with values in $\{0\}\cup\mu_3$. For $1\le T\le\infty$ put
\[
 a_T=\frac{\rho H_f(T;y)}{E_\xi(y)},\quad
 a_\infty=\frac{\rho G_f(y)}{E_\xi(y)},\quad
 p_T=F_\beta\!\left(\frac{\log T}{\log y}\right),\quad
 \epsy=(\log y)^{-1/12}+h^{-2}.
\]
For every $h$ as above, uniformly for $1\le T_1\le T_2\le\infty$, we have
\begin{equation}\label{eq:interval}\resultink
 |a_{T_2}-a_{T_1}|\le p_{T_2}-p_{T_1}+O(\epsy).
\end{equation}
Also, uniformly in $T$,
\begin{gather}
 |a_T|\le p_T+O(\epsy),\qquad
 |a_\infty-a_T|\le1-p_T+O(\epsy),\label{eq:disks}\\
 |a_T-p_Ta_\infty|^2
 \le p_T(1-p_T)(1-|a_\infty|^2)+O(\epsy).\label{eq:cov}
\end{gather}
Suppose now $y\to\infty$ and $h\to\infty$. If $|a_{T_*}|\to1$ for some
cutoff $T_*$, then
\begin{equation}\label{eq:saturate}\resultink
 \frac{\log T_*}{\log y}\to\infty,\qquad
 \rho|G_f(y)|\sim E_\xi(y),\qquad
 \sup_{T\ge1}\left|\frac{H_f(T;y)}{G_f(y)}-p_T\right|=o(1).
\end{equation}
More precisely, for $d_*=(1-|a_{T_*}|)_++\epsy=o(1)$ we have
$(1-p_{T_*})+(1-|a_\infty|)\ll d_*$. The complex error in
\eqref{eq:saturate} is $O(\sqrt{d_*})$, and uniformly for $1\le T\le\infty$,
\begin{equation*}\resultink
 \frac{|H_f(T;y)|}{|G_f(y)|}=p_T+O(d_*).
\end{equation*}
\noindent The implied constants are uniform in $T_*$.%
\zsavepos{stability-end}
\end{proposition}

The error tends to zero as soon as $h\to\infty$. We first separate
the small primes by a signed tail bound. For the other primes we
compare the same two cutoffs before taking absolute values. The
phase estimate in \eqref{eq:major} gives the term $h^{-2}$
without a logarithmic factor.

\begin{proof}
Put $L=\min\{h,(\log y)^{1/24}\}$. Then $L^{-2}\le\epsy\le2L^{-2}$.
Fix a sufficiently large absolute constant $L_0$. If $L\le L_0$
and $\log y>L_0^{24}$, then $h\le L_0$ and $\epsy$ is bounded away
from zero. In this case \eqref{eq:coarse}, \eqref{eq:localbound} and
$0\le p_T\le1$ give the inequalities after enlarging the constants.
We may therefore assume $L>L_0$. Set
\begin{equation}\label{eq:splitpoints}
 t_0=y^{1/L^3},\qquad z=y^{1/L^{13}},\qquad
 b_T=\log T-L^5\log z,\qquad b_\infty=\infty .
\end{equation}
Here $\log z\ge(\log y)^{11/24}$. In particular
\[
 m\le(\log y)^7\le(\log y)^{22/3}\le(\log z)^{16}.
\]
Thus \eqref{eq:sw} applies at $z$, at $t_0$ and at every later
endpoint. By \eqref{eq:ah}, $0\le(\beta-\widetilde a_h)\log L
\ll h^{-2}\log L=o(1)$ as $L\to\infty$. We keep the exact mean
in the first application of \eqref{eq:ratio}, obtaining
\begin{equation}\label{eq:ratios}
 \frac{E_\xi(y)}{E_\xi(z)}
 =L^{13\widetilde a_h}\big(1+O((\log z)^{-3})\big)\asymp L^{13\beta},
 \qquad
 \frac{E_\xi(t_0)}{E_\xi(y)}\ll L^{-3\beta}.
\end{equation}
If $T\le t_0$ then $H_f(T;y)=H_f(T;t_0)$. Equations \eqref{eq:coarse}
and \eqref{eq:delay} show that $|a_T|+p_T\ll L^{-3\beta}\ll\epsy$.

\smallskip\noindent\proofstep{A tail estimate with cancellation.}
The absolute bound used for completion in \cite[proof of Proposition 6]{DW}
has a factor $\log z$. This could be too large when $L$ grows slowly.
For $x>0$ define
\[
 R_j(x)=\sum_{\substack{a>x\\P^+(a)\le z}}\frac{f(a)(\log a)^j}{a}
 \quad(j=0,1),
\]
where the logarithmic weight is one when $j=0$. Absolute convergence for
fixed $z$ follows from the finite Euler product, also with the logarithmic
weight. We have $\sup_{x>0}|R_0(x)|\ll E_\xi(z)$ by subtracting the
prefix in \eqref{eq:coarse} from $G_f(z)$ and by using the full product
for $x<1$. The identity $\log a=\sum_{p^j\mid a,\ j\ge1}\log p$
and complete multiplicativity give
\[
 R_1(x)=\sum_{p\le z}\sum_{j\ge1}\frac{f(p)^j\log p}{p^j}R_0(x/p^j),
 \qquad \sup_{x>0}|R_1(x)|\ll E_\xi(z)\log z .
\]
Here $\sum_{p\le z}(\log p)/(p-1)\ll\log z$. For $x>1$, multiply
each term of $R_1(x)$ by
$1/\log a=1/\log x-\int_x^a \dd v/(v(\log v)^2)$.
Absolute convergence justifies the interchange and gives
\begin{equation}\label{eq:tail-log}
 R_0(x)=\frac{R_1(x)}{\log x}-\int_x^\infty
    \frac{R_1(v)}{v(\log v)^2}\,\dd v,\qquad
 |R_0(x)|\ll E_\xi(z)\frac{\log z}{\log x}.
\end{equation}

\smallskip\noindent\proofstep{The two cutoffs.}
For finite $T>t_0$ we have $b_T\ge(\log y)/(2L^3)$. Let $\cD$ consist
of all positive integers supported on $(z,y]$, including $1$.
Mertens' theorem gives $\sum_{d\in\cD}d^{-1}\ll L^{13}$.
As in \cite[(18)]{DW}, for $u>0$ and $v\ge0$ we have
\begin{equation}\label{eq:short}
 \sum_{\substack{d\in\cD\\u\le\log d\le u+v}}\frac1d
  \ll \frac{1+v}{u}L^{13}.
\end{equation}
To see this, insert $(\log d)/u\ge1$ and use
$\log d=\sum_{p^j\mid d}\log p$. With $d/p^j$ fixed, the sum of
$(\log p)/p^j$ over a logarithmic interval of length $v$ is $O(1+v)$
by Mertens' estimate for $j=1$ and absolute convergence for $j\ge2$.

Factor each $y$-smooth $n$ uniquely as $ad$ with $P^+(a)\le z$ and
$d\in\cD$. If $\log d\le b_T$ then $T/d\ge z^{L^5}$, so
\eqref{eq:tail-log} bounds the completion error, summed with weight
$1/d$, by $O(L^{13-5}E_\xi(z))$. For $b_T<\log d\le\log T$ the
harmonic mass satisfies
\[
 \sum_{\substack{d\in\cD\\b_T<\log d\le\log T}}\frac1d
 \ll L^{13}\frac{1+L^5\log z}{b_T}
 \ll L^{16}\big((\log y)^{-1}+L^{-8}\big)\ll L^8 .
\]
Using \eqref{eq:coarse} on the inner sum throughout this strip gives
\begin{equation}\label{eq:split}
 H_f(T;y)=G_f(z)\sum_{\substack{d\in\cD\\\log d\le b_T}}\frac{f(d)}d
             +O(L^8 E_\xi(z)).
\end{equation}
This is the decomposition of \cite[(19)]{DW} with our splitting parameters.
At $T=\infty$ it holds by exact factorization.

\smallskip\noindent\proofstep{Keeping the cutoff in the expansion.}
Partition $(\log z,\log y]$ at the integers into intervals
$I=(v_I,w_I]$ of length at most one. Define
\[
 B_I=\sum_{\log p\in I}\frac{f(p)}p,\qquad
 \mathcal B(b)=
 \sum_{\substack{n_I\ge0\\ \sum_I v_I n_I\le b}}
       \prod_I\frac{B_I^{n_I}}{n_I!}.
\]
We check that $\mathcal B(b_T)$ approximates the sum over $d$ before
normalization, with an error $O(1)$ uniform in $T$, including $\infty$.
First use ordered prime tuples, divided by $k!$ for length $k$, with
the original constraint $\sum_i\log p_i\le b_T$. The coefficient of
$d$ is multiplied by $1/\prod_p v_p(d)!$, where $v_p(d)$ is the
exponent of $p$ in $d$. Thus the error is bounded by
$\sum_{z<p\le y}p^{-2}\sum_{d\in\cD}1/d\ll L^{13}/z$.
For the original and rounded constraints alike, the tail $k>L^2$ is
bounded absolutely by
\[
 \sum_{k>L^2}\frac{(13\log L+O(1))^k}{k!}\ll1
\]
by Mertens' theorem and Stirling's formula. For $k\le L^2$, rounding
$\log p$ down to $v_I$ adds only integers in
$b_T<\log d\le b_T+L^2$, with total weight at most $1/d$ per integer.
For finite $T$ their harmonic mass is $\ll L^{18}/\log y\le L^{-6}$
by \eqref{eq:short}, and the strip is empty for $T=\infty$.
The multinomial formula for the rounded tuples gives $\mathcal B(b_T)$.
In particular, with a common complex number $c_z=\rho G_f(z)/E_\xi(y)$,
\begin{equation}\label{eq:master}
 a_T=c_z\mathcal B(b_T)+O(L^{8-13\beta})\qquad(t_0<T\le\infty).
\end{equation}
Here we used \eqref{eq:ratios} and $\rho|G_f(z)|\le E_\xi(z)$.
Since $\beta=3\sqrt3/(2\pi)>10/13$, both the completion and the
boundary cost $O(L^{-2})$ after normalization. In particular the
error here is $O(\epsy)$, even when $L=h$ grows arbitrarily slowly.

\smallskip\noindent\proofstep{Two bounds for the same prime interval.}
Write $r_I=\log(w_I/v_I)$ and $x_I=v_I/\log y$.
For every real $\theta$ and $p>z>m$,
\[
 \Rea(\ee^{\ii\theta} f(p))\le P(\ee^{-3\ii\theta}\xi(p)^3).
\]
This includes $f(p)=0$. Choose $\theta$ so that the rotated sum
is real and nonnegative, as in \cite[pp.~10--11]{DW}, and also
apply this inequality with $\theta=0$. By \eqref{eq:sw} and the
rotated and unrotated means of $P$, a common absolute constant $C_1>0$ gives
\[
 |B_I|\le\lambda_I:=\left(\beta+C_1/h^2\right)r_I+C_1v_I^{-3},
 \qquad \Rea B_I\le\widetilde a_h r_I+C_1v_I^{-3}.
\]
The additive errors also cover the short intervals at the two ends.
Put
\[
 c_I=\frac{B_I}{\lambda_I},\quad
 d_I=\frac{(\beta+C_1/h^2-\widetilde a_h)r_I}{\lambda_I},\quad
 \sigma=\sum_I\lambda_I d_I,\quad U=\exp\Big(\sum_I\lambda_I\Big).
\]
Then $|c_I|\le1$, $0\le d_I\le1-\Rea c_I$ and $d_I\ll h^{-2}$.
Since $\sum_I r_I=13\log L$ and $\sum_Iv_I^{-3}\ll(\log z)^{-2}$,
we have $\sigma\ll h^{-2}\log L$ and $\sigma^2\ll L^{-2}$.
By $\rho|G_f(z)|\le E_\xi(z)$ and \eqref{eq:ratios},
\begin{equation}\label{eq:marknorm}
 |c_z|U\le\exp\big(\sigma+O(L^{-2})\big).
\end{equation}
The term $\sigma$ can be larger than $L^{-2}$. We use the bounds on
$\Rea B_I$ to cancel its first-order contribution on every interval.

\smallskip\noindent\proofstep{The distribution of the rounded sum.}
Take independent Poisson variables $N_I$ of means $\lambda_I$ and put
$X_y=\sum_I x_I N_I$. For any fixed $a>0$,
\begin{equation}\label{eq:weighted-mass}
 \sum_I\lambda_I x_I^a\ll_a 1,\qquad
 \sum_I(\lambda_I-\beta r_I)x_I^a\ll_a h^{-2}+(\log z)^{-2}\ll L^{-2},
\end{equation}
since $r_I x_I^a\le\int_{v_I}^{w_I}(v/\log y)^a\,\dd v/v$.

In the Poisson process of Section~\ref{sec:law}, discard points at
most $L^{-13}$ and round those in $(x_I,w_I/\log y]$ down to $x_I$.
The resulting sum $X_y^0$ has counts of means $\beta r_I$, and
\[
 \E|X-X_y^0|\le\beta L^{-13}+\frac{13\beta\log L}{\log y}.
\]
By Markov's inequality at $L^{-4}$ and \eqref{eq:holder},
\[
 \sup_{u\in\mathbb R}\ab{\Prob(X_y^0\le u)-F_\beta(u)}
 \ll L^{-9}+\frac{L^4\log L}{\log y}+L^{-4\beta}\ll L^{-2}.
\]
We can realize $X_y=X_y^0+Y$ by adding independent Poisson counts of
means $\lambda_I-\beta r_I$ with weights $x_I$. Since $0<\beta<1$,
subadditivity and \eqref{eq:weighted-mass} give
$\E Y^\beta\le\sum_I(\lambda_I-\beta r_I)x_I^\beta\ll L^{-2}$.
Conditioning on $Y$ and using \eqref{eq:holder} once more gives
\begin{equation}\label{eq:rounded-law}
 \sup_{u\in\mathbb R}\ab{\Prob(X_y\le u)-F_\beta(u)}
 \ll L^{-2}+\E\min(1,Y^\beta)\ll L^{-2}.
\end{equation}
The displacement estimate is essential here, since the expected
number of added points can exceed $L^{-2}$.

\smallskip\noindent\proofstep{Cancellation on a prescribed interval.}
Fix $-\infty\le b\le b'\le\infty$, with $\mathcal B(-\infty)=0$, and put
\[
 A=\1_{\{b/\log y<X_y\le b'/\log y\}},\qquad p=\E A .
\]
We will show uniformly that
\begin{equation}\label{eq:major}\resultink
 |c_z|\cdot|\mathcal B(b')-\mathcal B(b)|\le p+O(L^{-2}).
\end{equation}
For each $I$, independently mark each of its $N_I$ points by a unit
complex number with mean $c_I$. For instance, write
$c_I=|c_I|\eta_I$ with $|\eta_I|=1$ and choose $\pm\eta_I$ with
probabilities $(1\pm|c_I|)/2$. Label the resulting types by $j=(I,\pm)$
and write $s_j$ for the mark and $\nu_j$ for $\lambda_I$ times its
probability. The binomial formula shows that the counts $n_j$
are independent Poisson variables of means $\nu_j$.
We write $j\sim I$ when $j$ comes from $I$.

Let $Z$ be the product of all marks times a fixed unit factor
chosen so that $M=\E(AZ)$ is real and nonnegative. Conditional on
the counts $N_I$, the unrotated product has mean $\prod_I c_I^{N_I}$.
Subtracting the two nested sums and using $\lambda_I c_I=B_I$ gives
\begin{equation}\label{eq:marked-sum}
 |\mathcal B(b')-\mathcal B(b)|=UM .
\end{equation}
Only the auxiliary counts and marks are random. The values $\chi(p)$ are fixed.

Write $n=(n_j)_j$ and let $e_j$ add one point of type $j$. Abbreviate
$A_j=A(n+e_j)$ and $A_{jk}=A(n+e_j+e_k)$. By \eqref{eq:rounded-law}
and \eqref{eq:holder}, for $j\sim I$,
\begin{equation}\label{eq:crossing}
 \Prob(A\ne A_j)\ll x_I^\beta+L^{-2}.
\end{equation}
Indeed the sum must lie within $x_I$ of one of the finite endpoints.
This bound holds for every translate of the interval, in particular
for $\Prob(A_k\ne A_{jk})$.

For $j\sim I$ set
\[
 g_j=\frac{d_I\,\overline{(s_j-1)}}{1-\Rea c_I},
 \qquad
 G=\sum_{j:n_j>0} n_jg_j A(n-e_j)-\sum_j\nu_jg_j A_j ,
\]
taking $g_j=0$ if the denominator vanishes. As
$\sum_{j\sim I}\nu_j|s_j-1|^2=2\lambda_I(1-\Rea c_I)$,
\begin{equation}\label{eq:markweights}
 \sum_{j\sim I}\nu_j g_j(s_j-1)=2\lambda_I d_I,\qquad
 \sum_{j\sim I}\nu_j|g_j|^2\le 2\lambda_I d_I.
\end{equation}
In particular $\sum_{j\sim I}\nu_j|g_j|\ll\lambda_I/h$ by
Cauchy--Schwarz. The two indicators in the definition of $G$ ensure
that, after multiplication by $A$, both configurations satisfy the
cutoff constraint.

For any integrable expression below we use the Poisson identity
\[
 \E[n_jH(n-e_j)]=\nu_j\E H(n),
\]
where the left integrand is zero for $n_j=0$. It follows by shifting
the index in the Poisson series. All sums over types are finite and
the counts have finite moments of every order. Adding a point of type
$j$ multiplies $Z$ by $s_j$. Hence
\begin{align*}
 \E[A(Z-1)G]
 &=\sum_j\nu_jg_j\E\big[AA_j\{(s_jZ-1)-(Z-1)\}\big]\\
 &=\sum_j\nu_jg_j(s_j-1)\E[AA_jZ]
   =2\sigma M+O(L^{-2}).
\end{align*}
Indeed, $g_j(s_j-1)\ge0$. Thus \eqref{eq:crossing}, \eqref{eq:markweights}
and \eqref{eq:weighted-mass} give
\[
 \sum_j\nu_jg_j(s_j-1)\E|AA_j-A|
 \ll\sum_I\lambda_I d_I(x_I^\beta+L^{-2})
 \ll h^{-2}(1+L^{-2}\log L)\ll L^{-2}.
\]

In $\E[A|G|^2]$, the terms using the very same point twice contribute
$\sum_j\nu_j|g_j|^2\E[AA_j]\le2\sigma p$. For distinct points apply
the shift identity twice. This includes equal types $j=k$, with
$n_j(n_j-1)$ ordered choices. Combining these terms with the two
cross terms and the square of the second sum in $G$ leaves
\[
 \sum_{j,k}\nu_j\nu_k g_j\overline{g_k}\,\E D_{jk},\qquad
 D_{jk}=A_{jk}A_jA_k+AA_jA_k-AA_jA_{jk}-AA_kA_{jk}.
\]
The expression $D_{jk}$ vanishes if $A_j=A$ and $A_{jk}=A_k$.
Interchanging $j,k$ gives a second such criterion. Thus for
$j\sim I$, $k\sim I'$ we obtain from \eqref{eq:crossing}
\[
 \E|D_{jk}|\ll\min(x_I,x_{I'})^\beta+L^{-2}
 \le (x_I x_{I'})^{\beta/2}+L^{-2}
\]
up to an absolute constant. Hence, by \eqref{eq:markweights},
\[
 \sum_{j,k}\nu_j\nu_k|g_jg_k|\E|D_{jk}|
 \ll h^{-2}\left\{
 \Big(\sum_I\lambda_I x_I^{\beta/2}\Big)^2+
 L^{-2}\Big(\sum_I\lambda_I\Big)^2\right\}
 \ll L^{-2}
\]
using \eqref{eq:weighted-mass} and $\sum_I\lambda_I\ll\log L$.
This proves $\E[A|G|^2]\le2\sigma p+O(L^{-2})$.

Since $2\Rea((Z-1)G)\le |Z-1|^2+|G|^2$ and $|Z|=1$, we obtain
\[
 4\sigma M\le \E[A|Z-1|^2]+\E[A|G|^2]+O(L^{-2})
 \le 2(p-M)+2\sigma p+O(L^{-2}).
\]
In view of \eqref{eq:marknorm} and $\sigma^2\ll L^{-2}$,
\[
 |c_z|UM\le\exp\big(\sigma+O(L^{-2})\big)
 \left(\frac{1+\sigma}{1+2\sigma}\,p+O(L^{-2})\right)
 = p+O(L^{-2}).
\]
Together with \eqref{eq:marked-sum} this proves \eqref{eq:major},
including intervals of arbitrarily small probability.

\smallskip\noindent\proofstep{Returning to the cutoffs.}
For finite $T>t_0$, the shift $b_T/\log y-\log T/\log y=-L^{-8}$
costs $O(L^{-8\beta})$ by \eqref{eq:holder}. Thus \eqref{eq:rounded-law}
gives $\Prob(X_y\le b_T/\log y)=p_T+O(L^{-2})$, also at $T=\infty$.
For $t_0<T_1\le T_2\le\infty$, apply \eqref{eq:major} at
$b_{T_1},b_{T_2}$ in \eqref{eq:master}. This gives \eqref{eq:interval}.
Applying \eqref{eq:major} with endpoints $-\infty$ and $b_T$ in
\eqref{eq:master} gives $|a_T|\le p_T+O(\epsy)$ for $T>t_0$.
For $T_1\le t_0$ the triangle inequality costs only
$|a_{T_1}|+p_{T_1}=O(\epsy)$ beyond this prefix bound.
This proves \eqref{eq:interval} in all cases. Taking $T_2=\infty$
gives the complementary estimate in \eqref{eq:disks}.

\smallskip\noindent\proofstep{Recovering the phase.}
For $p=p_T$, the identity
\[
 |a_T-pa_\infty|^2=(1-p)|a_T|^2+p|a_\infty-a_T|^2
                  -p(1-p)|a_\infty|^2
\]
gives \eqref{eq:cov} on inserting \eqref{eq:disks}, since
$(1-p)p^2+p(1-p)^2=p(1-p)$. No division by $p$ or $1-p$ is needed.
At $T_*$ the prefix bound gives $1-p_{T_*}\ll d_*$, and the complement
then satisfies $|a_\infty-a_{T_*}|\ll d_*$. By \eqref{eq:localbound},
$0\le1-|a_\infty|\ll d_*$. For $d_*=o(1)$ we may divide
\eqref{eq:cov} by $|a_\infty|^2\ge1/4$, obtaining the uniform error
$O(\sqrt{d_*})$ for the complex ratio $H_f(T;y)/G_f(y)$.
The sharper estimate for the modulus follows directly from \eqref{eq:disks},
\[
 p_T-O(d_*)\le |a_\infty|-|a_\infty-a_T|
 \le |a_T|\le p_T+O(d_*).
\]
Indeed, $|a_T|/|a_\infty|=p_T+O(d_*)$ since $0\le p_T\le1$.
As $F_\beta(u)<1$ for finite $u$, we also have
$\log T_*/\log y\to\infty$.
\end{proof}

\subsection{Sharpness of the two stability estimates}\label{sec:sharp}

Changing the values at primes above $\sqrt y$ leaves the sum up to
$\sqrt y$ fixed. We choose the change so that it rotates the full product
to first order while decreasing its modulus only to second order.

\begin{proposition}[Sharp dependence on the deficit]\label{prop:sharp}
\leavevmode\zsavepos{sharpness-start}%
Under the hypotheses of Proposition~\ref{prop:stab}, there exist sequences with $h\to\infty$,
$d_*\to0$ and $\chi$ primitive cubic of squarefree conductor for which,
writing $p_*=p_{\sqrt y}=F_\beta(1/2)$ and $Z=H_f(\sqrt y;y)/G_f(y)$, we have
\begin{equation}\label{eq:sharp}\resultink
 \frac{|Z-p_*|}{\sqrt{d_*}}\ \longrightarrow\
 p_*\sqrt{2\beta\log 2},\qquad
 \frac{|Z|-p_*}{d_*}\ \longrightarrow\ p_* .
\end{equation}
Both limits hold for $T_*=\infty$ and for $T_*=y^{\log y}$.\zsavepos{sharpness-end}
\end{proposition}

\begin{proof}
Let $j\ge2$ tend to infinity, and set $m=5^j$, $h=\ph(m)=4\cdot5^{j-1}$ and
$y=\exp(h^{24})$. The integer $3$ generates the units modulo $5^j$.
Indeed its order modulo $5$ is four and
$v_5(3^{4k}-1)=1+v_5(k)$ for $k\ge1$ by lifting the exponent.
Define $\xi$ by $\xi(3)=e(1/h)$. Its order $h$ exceeds $\ph(5^{j-1})$,
so it is primitive. Since $3^{h/2}\equiv-1\bmod 5^j$, it is odd.
Also $\ord(\xi^3)=h$ as $3\nmid h$, and $m\le(\log y)^7$.

For $v\in\mu_h$, let $g(v)$ maximize the real part among the elements
of $\mu_3\bar v$, breaking a tie by taking positive imaginary part.
The map $v\mapsto v^3$ permutes $\mu_h$, so the only tie is at $v=-1$.
Pairing conjugates elsewhere and using \eqref{eq:ah} gives
\[
 \frac1h\sum_{v\in\mu_h}g(v)=\widetilde a_h+\frac{\ii\sqrt3}{2h}.
\]
Put $\theta=2\pi\lfloor\sqrt h\rfloor/h$. We prescribe two sets of prime
values, indexed by $\nu\in\{0,\theta\}$. For $2<p\le y$, $p\ne5$, set
\[
 f_\nu(p)=
 \begin{cases}
  g(\xi(p)),&p\le\sqrt y,\\
  \ee^{\ii\nu}g(\ee^{\ii\nu}\xi(p)),&p>\sqrt y .
 \end{cases}
\]
Here $\ee^{\ii\theta}\in\mu_h$ and $g(v)\in\mu_3\bar v$, so
$\chi_\nu(p)=\xi(p)f_\nu(p)$ belongs to $\mu_3$ in both cases.
In particular $\chi_\nu(3)=1$ since $2\pi/h<\pi/3$.
Choose the same $\chi_\nu(2)$ attaining $U_2(\xi(2))$ in both models
and put $\chi_\nu(5)=1$.

Apply \cite[Proposition 14]{DW} separately to the two prescriptions,
with order $g=3$, $X=\exp(9y)$, $v=1$ and all $b_p=0$.
We have $y\le(\log X)/(4\ph(3))$ and $\chi_\nu(3)=1$ as required.
This gives primitive cubic characters of squarefree conductors in $(X,2X]$.

Write $f_\nu=\chi_\nu\xbf$, $G_\nu=G_{f_\nu}(y)$ and
$Z_\nu=H_{f_\nu}(\sqrt y;y)/G_\nu$. The conductors may differ, but the
values at all primes up to $\sqrt y$ agree. Thus $Z_0$ and $Z_\theta$
have the same numerator and $\rho$ is common to both characters.
By construction $\rho|G_0|=E_\xi(y)$. For each reduced class
$a\bmod m$, Siegel--Walfisz and partial summation give
\[
 \sum_{\substack{\sqrt y<p\le y\\p\equiv a\bmod m}}\frac1p
   =\frac{\log 2}{h}+O((\log y)^{-3})
\]
uniformly, since $m\le\log\sqrt y$. The values of $\xi$ run through
$\mu_h$ exactly once, and multiplication by $\ee^{\ii\theta}$ permutes
that group. Expanding the logarithms of the Euler factors and setting
$b_0=\beta\log 2$, we obtain
\begin{equation}\label{eq:rotation}
 \begin{aligned}
 L_\theta:=\log\frac{G_\theta}{G_0}
 &= (\ee^{\ii\theta}-1)\left(\widetilde a_h+\frac{\ii\sqrt3}{2h}\right)\log 2
     +O\!\left(h(\log y)^{-3}+y^{-1/2}\right)\\
 &=\ii b_0\theta-\tfrac12 b_0\theta^2+O(h^{-3/2}).
 \end{aligned}
\end{equation}
Higher prime powers contribute $O(y^{-1/2})$. Since $\theta\asymp h^{-1/2}$,
the tie at $-1$ contributes $O(\theta/h)$, replacing $\widetilde a_h$
by $\beta$ costs $O(\theta/h^2)$, and the Taylor remainder is
$O(\theta^3)$. Also $h(\log y)^{-3}=h^{-71}$.

For $\nu\in\{0,\theta\}$ put
\[
 a_T^{(\nu)}=\frac{\rho H_{f_\nu}(T;y)}{E_\xi(y)},\qquad
 d_\nu(T)=(1-|a_T^{(\nu)}|)_++\epsy .
\]
Since $\epsy=2/h^2=o(\theta^2)$, \eqref{eq:rotation} gives
\[
 d_0(\infty)=\epsy,\qquad
 d_\theta(\infty)=1-\exp(\Rea L_\theta)+\epsy\sim\tfrac12 b_0\theta^2 .
\]
The map $z\mapsto(1-|z|)_+$ is $1$-Lipschitz. At $T_*=y^{\log y}$,
the proof of \eqref{eq:tail-log} with $z=y$ therefore gives
\[
 |d_\nu(T_*)-d_\nu(\infty)|\le |a_{T_*}^{(\nu)}-a_\infty^{(\nu)}|
 \ll\frac{\log y}{\log T_*}=h^{-24}=o(\epsy).
\]
Thus $d_0(T_*)\sim\epsy$ and $d_\theta(T_*)\sim b_0\theta^2/2$ for either cutoff.

Apply Proposition~\ref{prop:stab} to $\chi_0$ at $T=\sqrt y$.
Its two estimates give $Z_0=p_*+o(\theta)$ and $|Z_0|=p_*+o(\theta^2)$.
Since $Z_\theta=Z_0\ee^{-L_\theta}$ and
$|Z_\theta|=|Z_0|\ee^{-\Rea L_\theta}$, \eqref{eq:rotation} yields
\[
 Z_\theta-p_*=-\ii p_* b_0\theta+o(\theta),\qquad
 |Z_\theta|-p_*=\tfrac12 p_* b_0\theta^2+o(\theta^2).
\]
Taking $Z=Z_\theta$ and $d_*=d_\theta(T_*)$ gives \eqref{eq:sharp}.
\end{proof}

The two positive limits rule out uniform errors of $o(\sqrt{d_*})$ for
the complex ratio and $o(d_*)$ for its modulus. At $T_*=\infty$
the second limit also attains a one-sided leading constant. Indeed,
if $d_*\to0$ and $\epsy=o(d_*)$, then \eqref{eq:disks} gives
\[
 \frac{|H_f(T;y)|}{|G_f(y)|}
 \le\frac{p_T+O(\epsy)}{1-d_*+\epsy}
 =p_T+p_Td_*+o(d_*)
\]
uniformly in $T$. Equality to this order holds in the example at
$T=\sqrt y$.

\subsection{A lower bound for the interval error}\label{sec:ties}

At a tie, switching between two maximizing roots preserves the
modulus of the Euler product. We use this freedom to change its
argument while keeping a prescribed prefix fixed. Write
\[
 \mathcal R_y(\chi,\xi)=
 \sup_{1\le T_1\le T_2\le\infty}
 \big\{|a_{T_2}-a_{T_1}|-(p_{T_2}-p_{T_1})\big\}.
\]

\begin{proposition}[Dependence on the order]\label{prop:interval-sharp}
\leavevmode\zsavepos{interval-sharp-start}%
There is a sequence as in Proposition~\ref{prop:stab} with
$h\to\infty$, $y=\exp(h^{48})$ and $\chi$ primitive cubic of squarefree
conductor such that, for $p_*=F_\beta(1/2)$,
\begin{equation}\label{eq:tie-lower}\resultink
 \liminf h^2\mathcal R_y(\chi,\xi)
 \ \ge\ \frac{3p_*(\log 2)^2}{16(1-p_*)}>0.
\end{equation}
In particular, the term $h^{-2}$ in \eqref{eq:interval} cannot be
replaced uniformly by $o(h^{-2})$.\zsavepos{interval-sharp-end}
\end{proposition}

\begin{proof}
Take $m=5^j$, $h=\ph(m)$ and $\xi(3)=e(1/h)$ as in the proof of
Proposition~\ref{prop:sharp}, now with $y=\exp(h^{48})$. Use the
prescription for $\chi_0$ in that proof, with this new $y$, except
at primes $\sqrt y<p\le y$ with $\xi(p)=-1$. At these primes prescribe
\[
 f_\pm(p)=\ee^{\pm\ii\pi/3},\qquad \chi_\pm(p)=-f_\pm(p).
\]
Both choices of $\chi_\pm(p)$ are cube roots of unity and both
choices of $f_\pm(p)$ have maximal real part. As before,
$\chi_\pm(3)=1$ and $y\le(\log X)/8$ for $X=\exp(9y)$.
Apply \cite[Proposition 14]{DW} to each prescription with $g=3$,
$v=1$ and $b_p=0$. The resulting characters have the required
primitivity and squarefree conductors. Put $f_\pm=\chi_\pm\xbf$,
$G_\pm=G_{f_\pm}(y)$ and $Z_\pm=H_{f_\pm}(\sqrt y;y)/G_\pm$.
Then $\rho|G_\pm|=E_\xi(y)$, and the numerators of $Z_+$ and $Z_-$ agree.

Since $\xi$ has order $\ph(m)$, the condition $\xi(p)=-1$ specifies
one reduced residue class. Siegel--Walfisz and partial summation as in
Proposition~\ref{prop:sharp} give
\begin{align*}
 \log(G_+/G_-)
 &=\ii\sqrt3\sum_{\substack{\sqrt y<p\le y\\ \xi(p)=-1}}\frac1p
   +O(y^{-1/2})\\
 &=\frac{\ii\sqrt3\log 2}{h}+O((\log y)^{-3}+y^{-1/2}).
\end{align*}
Here the logarithm is the difference of the convergent Euler logarithms.

Let $b_h=\max_\pm\mathcal R_y(\chi_\pm,\xi)$. The choice $T_1=T_2$
and Proposition~\ref{prop:stab} give $0\le b_h\ll h^{-2}$ since
$(\log y)^{-1/12}=h^{-4}$. Using \eqref{eq:ratio} with lower endpoint
$\exp h$, which is allowed since $m=5h/4\le h^{16}$, gives
\[
 E_\xi(y)\gg h^{47\widetilde a_h}E_\xi(\exp h)\gg h^{47\widetilde a_h}.
\]
Consequently $|a_1|=o(h^{-2})$ for either choice. Apply the definition of
$b_h$ to $(1,\sqrt y]$ and $(\sqrt y,\infty]$, adding back $a_1$
for the first interval. For each character we obtain
\[
 |a_{\sqrt y}|\le p_*+b_h+o(h^{-2}),\qquad
 |a_\infty-a_{\sqrt y}|\le1-p_*+b_h .
\]
As $|a_\infty|=1$, the squared identity used for \eqref{eq:cov} yields
\[
 |Z_\pm-p_*|^2\le 4p_*(1-p_*)b_h+o(h^{-2}).
\]
In particular $Z_\pm\to p_*>0$. We may now divide the two ratios.
Since $Z_-/Z_+=G_+/G_-$,
\[
 \frac{p_*\sqrt3\log 2+o(1)}{h}
   =|Z_--Z_+|\le 2\max_\pm|Z_\pm-p_*|.
\]
Squaring proves \eqref{eq:tie-lower} upon selecting, for each $j$,
a character attaining $b_h$.
\end{proof}

These sharpness results concern the uniform estimates of
Proposition~\ref{prop:stab}. In both examples $m=5h/4$ and
$\log_2 y\asymp\log h$, so they lie outside the conductor range
used for near-maximal products below. The optimal errors on
$\T_Q^*(V)$ remain open.

\section{The Euler product and the auxiliary conductor}\label{sec:cal}

For large real $x$ put $D_x=\log_2 x$, $H_x=\log D_x$, and set
\begin{equation}\label{eq:P}
 \cP(x)=\max_{\substack{3\le m\le D_x^7\\
              \xi\bmod m\ \mathrm{primitive,\ odd}}}K_\xi(\log x).
\end{equation}
This is $P_3(x)$ in \cite[(1)]{DW}. It is nondecreasing by
\eqref{eq:localbound}. Equations (36), (44) and (39) of \cite{DW} give
\begin{align}
 (c_3-o(1))D_x^\beta\frac{(\log_2 H_x)^\delta}{H_x^{1/4}}
 &\le\cP(x)\ll D_x^\beta\frac{(\log H_x)^\delta}{H_x^{1/4}},
 \label{eq:bounds}\\
 \frac{\cP(x)}{\cP(X)}&\longrightarrow s^\beta
 \quad\text{if }x\le X,\ x\to\infty,\ D_x/D_X\to s\in(0,1].
 \label{eq:regular}
\end{align}
Here $H_x=\log_3 x$ and $\log_2 H_x=\log_5 x$.
We work in the range
\begin{equation}\label{eq:genrange}
 V\to\infty,\qquad V\le(1-\eta)\cP(Q)
 \qquad(0<\eta<1\ \text{fixed}).
\end{equation}
By \eqref{eq:bounds} this contains \eqref{eq:range} for an appropriate $\eta$.

\begin{lemma}[Order and conductor]\label{lem:order}
Put $A=\log_2 y$ for $y\to\infty$. Take $\xi$ odd and primitive of
conductor $m\le(\log y)^7$. Suppose, with a fixed implied lower constant,
\begin{equation}\label{eq:level}
 K_\xi(y)\gg (\log y)^\beta A^{-1/4}L_0,\qquad
 1\le L_0\le(\log A)^\delta .
\end{equation}
Then
\begin{equation}\label{eq:morder}
 \sqrt{A/\log_2 A}\ll h\le m\ll
 \sqrt A\,(\log A)^{2\delta}/L_0^2,\qquad
 m/h\ll(\log A)^{2\delta}/L_0^2 .
\end{equation}
In particular one can take $L_0=(\log_2 A)^\delta$ whenever
$K_\xi(y)\gg\cP(\exp y)$.
\end{lemma}

\begin{proof}
We keep the order $h$ in the argument of \cite[Section 13]{DW}.
To make the modulus restriction in their (16) explicit, for $m>A^2$
take $u=\exp(A+m^{1/16})$. Then $m\le(\log u)^{16}$ and $m<u<y$
for large $y$, since $m\le(\log y)^7$. Mertens' theorem, omitting
the primes dividing $m$, gives $E_\xi(u)\ll(\ph(m)/m)\log u$.
Using \eqref{eq:ratio} with $\widetilde a_h\le\beta$, we obtain
\[
 K_\xi(y)\ll(\log y)^\beta\frac{(A+m^{1/16})^\delta}{\sqrt m}
 =o((\log y)^\beta A^{-1/4}).
\]
For $m\le A^2$ the estimate needed is
\begin{equation}\label{eq:loss}
 K_\xi(y)\ll(\log y)^\beta
   \frac{(\log m)^\delta}{\sqrt m}\exp\left(-\frac{\kappa A}{2h^2}\right).
\end{equation}
For $p>m$, every power $\xi^{3j}$ with $h\mid j$ is one, so the
principal contribution is $\widetilde a_h$. We use \cite[(42)]{DW} only in the form
\[
 \left|\Rea\sum_{m<p\le y}\frac{\nu(p)}p\right|\ll1
 \quad\text{for non-real $\nu\bmod m$ and $y\ge m\ge3$}.
\]
The powers here can be imprimitive, as allowed there. Pairing $j$ with
$-j$ and using the real, absolutely summable Fourier coefficients bounds
the total from non-real powers by $O(1)$. The real nonprincipal
frequencies $j\equiv h/2\bmod h$ have total absolute weight $O(h^{-2})$.
For their prime sum, Mertens' theorem up to $\ee^m$ and Siegel--Walfisz
beyond give $O(\log m)$. Thus
\begin{align*}
 \sum_{m<p\le y}\frac{1-P(\xi(p)^3)}p
 &=(1-\widetilde a_h)(A-\log_2 m)+O(1+(\log m)/h^2)\\
 &\ge\delta(A-\log_2 m)+\frac{\kappa A}{2h^2}-O(1)
\end{align*}
by \eqref{eq:ah} and $\log m=o(A)$. Bound the factors through $m$
by \eqref{eq:localbound}, and use \eqref{eq:project} for $p>m$.
Omitting the primes dividing $m$ from Mertens' product contributes
$\ph(m)/m$. This gives \eqref{eq:loss}.

Combining \eqref{eq:loss} with \eqref{eq:level} and writing $v=A/h^2$ gives
\[
 m\ll\sqrt A\,(\log A)^{2\delta}L_0^{-2}\ee^{-\kappa v},
 \qquad
 1\le\frac mh\ll v^{1/2}\ee^{-\kappa v}(\log A)^{2\delta}L_0^{-2}.
\]
Taking logarithms for $v\ge1$ gives
$\kappa v\le\frac12\log v+2\delta\log_2 A+O(1)$, whence
$v\ll\log_2 A$. Also $v^{1/2}\ee^{-\kappa v}$ is bounded. This proves
\eqref{eq:morder}, with constants depending only on the lower constant.
The final assertion is \eqref{eq:bounds} with $x=\exp y$.
\end{proof}

\section{Uniform reduction to one primitive twist}\label{sec:arcs}

\subsection{Removing large prime factors}
In the cubic case the squarefree family in \cite{DW} is precisely the
family with $3\nmid q$. At $3$ a nontrivial cubic local character has
conductor $9$. At $p\ne3$ it factors modulo $p$, with no nontrivial
component possible at $2$. By \cite[(26)]{DW} the full and squarefree
dyadic families both have size $\asymp W$ for $W<q\le2W$, since $3$
has two positive divisors. Thus $\#\F_3(Q)\asymp Q$.

For a parameter $U$ satisfying
\[
 U\to\infty,\qquad U=o\left(\frac{\log Q}{(\log_2 Q)^2}\right),\qquad
 y=U(\log U)^{100},
\]
fix a constant $C_0$ for the bound (20) of \cite[Proposition 11]{DW}.
Call $\chi\in\F_3(Q)$ admissible at $y$ if $q\ge\sqrt Q$ and
\begin{equation}\label{eq:rough}
 \sup_{\alpha\in\mathbb R}
 \ab{\sum_{\substack{n\le q\\P^+(n)>y}}\frac{\chi(n)e(n\alpha)}n}\le C_0.
\end{equation}
Write $\mathcal B_Q(U)$ for the set of nonadmissible characters in
$\F_3(Q)$. We claim that
\begin{equation}\label{eq:badcount}
 \#\mathcal B_Q(U)\le o(Q\ee^{-U})+O(\sqrt Q).
\end{equation}
Use $W<q\le2W$ with $W=Q/2^j\ge\sqrt Q$, $j\ge1$. In each block
$U\le\log W/(\log_2 W)^2$ eventually. Proposition~11 of \cite{DW}
applies with their $Q=W$, their $R=U$ and $y_1=y$.
It bounds the failures of \eqref{eq:rough} by $o(W\ee^{-U})$
for the full family, hence also for its squarefree subset. This is
uniform in the blocks since $\min W\to\infty$, $U\to\infty$ and the
proposition is uniform on this parameter range. Summing with
$\sum W\le Q$ and counting the remaining $q\le2\sqrt Q$ trivially
by the dyadic size estimate proves \eqref{eq:badcount}.
Whenever $0<\Phi_Q(V)<1$, division by $\#\T_Q(V)\asymp Q\ee^{-R}$ gives
\begin{equation}\label{eq:exceptional}
 \frac{\#(\mathcal B_Q(U)\cap\T_Q(V))}{\#\T_Q(V)}
 \le o(\ee^{R-U})+O(Q^{-1/2}\ee^R).
\end{equation}
The parameter $U$ is fixed before selecting characters in each application.
No simultaneous exceptional set for a continuum of $U$ is needed.

\subsection{Selection and the complex coefficient}

Let $A=\log_2 y$ and $J_y=\lfloor(\log y)^6\rfloor$. We first allow
primitive characters of either parity. A character $\xi$ of conductor
$m\le J_y$ is selected if
\begin{equation}\label{eq:select}
 \max_{t\in[-1,1]}\Rea\sum_{p\le y}
       \frac{\chi(p)\overline{\xi(p)}}{p^{1+\ii t}}\ \ge\ \frac34 A .
\end{equation}

\begin{lemma}\label{lem:unique}
For every sufficiently large $y$ and every $\chi$, at most one primitive
character of conductor at most $J_y$ satisfies \eqref{eq:select}.
\end{lemma}
\begin{proof}
Suppose there are two distinct candidates and take maximizing $t_i$.
Put $v_i=(\xi_i(p)p^{\ii t_i}/\sqrt p)_{p\le y}$ and
$w=(\chi(p)/\sqrt p)_{p\le y}$. The character
$\nu=\xi_1\overline{\xi_2}$ modulo $m_1m_2\le J_y^2$ is nonprincipal
by uniqueness of the primitive inducing character. For $|t|\le2$,
\[
 \Rea\sum_{p\le y}\frac{\nu(p)}{p^{1+\ii t}}
 =\log |L(1+1/\log y+\ii t,\nu)|+O(1)
 \le\log\log(3m_1m_2)+O(1).
\]
For the equality, the cost of the shift on $p\le y$ and the tail beyond
$y$ are both $O(1)$ by partial summation. Higher powers also cost $O(1)$.
For the inequality, truncate at the modulus and use periodicity on the
tail. Hence $\Rea\langle v_1,v_2\rangle\le C_2\log A$, while each squared
norm is at most $A+O(1)$. Cauchy--Schwarz gives
$3A/2\le\|w\|\|v_1+v_2\|\le(\sqrt2+o(1))A$, a contradiction.
\end{proof}

\begin{lemma}[Rational approximation with phase]\label{lem:arc}
For a primitive $\chi$ in our cubic family, assume \eqref{eq:rough},
$y\to\infty$ and $q\ge y$. Let $J'$ be an integer with
$J'\asymp(\log y)^6$ and $J'\le J_y$. Use \eqref{eq:dir} with $J'$
in place of $J$. If the selected character exists, is odd and has
$m\mid r$, then, with
$\Omega_{\chi,\xi}=\ii\,\tau(\chi)\overline{\tau(\xi)}/\sqrt{qm}$,
\begin{equation}\label{eq:arc}\resultink
 S_\chi(\alpha)=\Omega_{\chi,\xi}\,\xi(a)
   \frac{\sqrt m}{\pi\ph(m)}\,
   \overline{C(r/m)H_f(T;y)}
   +O((\log y)^{4/5}).
\end{equation}
In every other case $S_\chi(\alpha)=O((\log y)^{4/5})$. The constants
are uniform in $\alpha$ and in the admissible approximations.
\end{lemma}

\begin{proof}
We adapt the argument of \cite[Proposition 7]{DW}, retaining the phase
and proving uniformity in the rational approximation. In their notation
one can take the dyadic parameter $q/2$ and $y_1=y\le q$, so their
(20) is \eqref{eq:rough} and (21) is empty. We do not apply their
conclusion about the maximum at an arbitrary point.

Since $\chi$ is even, P\'olya's Fourier expansion
\cite[(2.1)--(2.2)]{LN} truncated at $q$ and \eqref{eq:rough} give
\[
 S_\chi(\alpha)=
 \frac{\ii\tau(\chi)}{2\pi\sqrt q}\,
 \overline{\sm{q}{y}\frac{\chi(n)}n
                 \bigl(e(n\alpha)-e(-n\alpha)\bigr)}+O(1).
\]
Indeed the untruncated positive and negative frequencies enter with
$\overline{\chi(n)}(e(n\alpha)-e(-n\alpha))$. Conjugating the difference
introduces the minus sign that converts $1/\ii$ to $\ii$. For uniformity
at jumps, the Fourier remainder for the periodic sawtooth truncated at
$q$ is $O(\min(1,1/(q\|t\|)))$, by summation by parts away from
integers and the boundedness of the partial sine sums with coefficients
$1/n$. Here $\|t\|$ denotes distance to the nearest integer, with the
bound interpreted as $O(1)$ at an integer. Summing this estimate at
$t=\alpha-k/q$ over $1\le k\le q$ costs $O(1+\log q)$ before
normalization, including the possible half jump.

For an exact fraction the next replacement is an identity. Otherwise
apply \cite[Lemma 4.1, pp.~137--138]{G} to both signs.
Here $x=q\ge y\ge16$, $M=J'\ge4$, the fractions $\pm a/r$ are
reduced and $|\alpha-a/r|\le1/(rJ')$. The cutoff of that lemma is
$T\ge J'$, so its auxiliary parameter $\lfloor J'/2\rfloor$ is in
$[2,T/2]$. The error is
$O(\log J'+(\log J')^{3/2}(\log y)^2/\sqrt{J'}+\log_2 y)=O(A)$.
This replaces $\alpha$ by $a/r$ and the cutoff $q$ by $T$.
In the conjugated sum write $n=dk$, where $d=(n,r)$ and $s=r/d$.
Then $(k,s)=1$, and each $d\mid r$ is $y$-smooth. On the units modulo
$s$ expand $e(ak/s)-e(-ak/s)$ in the characters $\overline{\psi(k)}$.
After summing over $k\le T/d$ we obtain
\begin{equation}\label{eq:expand}
 \sum_{d\mid r}\frac{\chi(d)}d
 \sum_{\psi\bmod s} b_s(\psi) H_{\chi\bar\psi}(T/d;y),\qquad
 b_s(\psi)=\frac{1-\psi(-1)}{\ph(s)}\,\overline{\psi(a)}\,\tau(\psi).
\end{equation}
Only odd characters occur and $\sum_\psi|b_s(\psi)|^2\le4$ by Parseval.

\smallskip\noindent\proofstep{The remainder from Dong--Wang.}
For each $s$, prime the sum over odd $\psi$ to omit the lift of the
selected odd twist if it occurs. We use the estimate proved in the
paragraph on other characters in \cite[proof of Proposition 7, pp.~12--13]{DW},
\begin{equation}\label{eq:other}
 \sum_{d\mid r}\frac{\chi(d)}d
 \sum_{\psi\bmod s}' b_s(\psi)H_{\chi\bar\psi}(T/d;y)
 \ll(\log y)^{3/4}A^4.
\end{equation}
Here their $y_1=y$, so (21) there is vacuous. Their selection among
odd primitive characters of conductor dividing $r$ agrees with ours
on that list by Lemma~\ref{lem:unique}. If our selected character
is even or its conductor does not divide $r$, the list has no selected
member. The estimate uses $r\le J_y$ and $T\ge r$, both of which hold
because $q\ge y\ge J'$ eventually and $|r\alpha-a|\le1/J'$.
For clarity, the following details explain its independence of the
maximizing point.

For fixed $d$ the recombined coefficient
$\sum_\psi' b_s(\psi)\overline{\psi(n)}$ has modulus at most four by
orthogonality and Parseval. Thus one first truncates at
$U_d=\min(T/d,\exp((\log y)^2))$, with error $O((\log y)/y)$ by
Rankin's trick with exponent $1/\log y$. Next use the smoothed weight
$W=\1_{[-1,\log U_d]}*K$ on $\log n$, where $K$ is Schwartz of integral
one, with $\widehat K(t)=\int K(v)\ee^{-\ii tv}\,\dd v$ supported in $[-1,1]$.
The recombined error is $O(1)$ by the bounded harmonic mass on each unit
interval and the rapid decay away from the endpoints. We have
$\|\widehat W\|_1\ll\log(2+\log U_d)\ll A$ by integrating the bound
$\ll\min(1+\log U_d,1/|t|)$ over $[-1,1]$.
Writing $G_\psi(t;z)=\prod_{p\le z}(1-\chi(p)\overline{\psi(p)}
p^{-1-\ii t})^{-1}$, the smoothed expression is
\[
 \frac1{2\pi}\int_{-1}^1\widehat W(-t)
 \sum_{\psi\bmod s}' b_s(\psi)G_\psi(t;y)\,\dd t .
\]
Set $Z_0=(\log y)^{16}$, $G_\psi=G_\psi(t;y)$ and $B_\psi=G_\psi(t;Z_0)$.
Their logarithms below are defined by the convergent series at each Euler factor.
The primitive character inducing each term fails \eqref{eq:select},
so $|G_\psi|\ll(\log y)^{3/4}A$, with the factor $A$ covering
$\exp(\sum_{p\mid s}1/p)\ll\log(3s)$. Also $|B_\psi|\ll A$ and
$|\sum_\psi'b_s(\psi)B_\psi|\ll A$ by recombination. Orthogonality for
the linear prime terms in the Euler logarithms gives
\[
 \sum_{\psi\bmod s}|\log G_\psi-\log B_\psi|^2
 \ll\ph(s)\sum_{b\in(\mathbb Z/s\mathbb Z)^\times}
 \left(\sum_{\substack{Z_0<p\le y\\p\equiv b\bmod s}}\frac1p\right)^2
 +sZ_0^{-2}\ll A^2 .
\]
The higher powers cost $O(Z_0^{-1})$ per logarithm. The inner prime sum
is $O(A/\ph(s))$ by Brun--Titchmarsh and partial summation since
$Z_0\ge s^2$. Integrating the exponential along the segment between
the Euler logarithms gives
$|G_\psi-B_\psi|\le|\log G_\psi-\log B_\psi|\max(|G_\psi|,|B_\psi|)$.
Cauchy--Schwarz and Parseval bound the inner character sum in the integral
by $O((\log y)^{3/4}A^2)$. The factors $\|\widehat W\|_1$ and
$\sum_{d\mid r}1/d\ll A$ prove \eqref{eq:other} uniformly.

\smallskip\noindent\proofstep{The selected lifts.}
If there is an odd selected twist with $m\mid r$, put $l=r/m$.
The lifts correspond to $dv=l$, $s=mv$. For the lift $\psi$ of
$\xi$, inclusion--exclusion of primes dividing $v$ in the Gauss sum
leaves only the divisor $v$ itself, since the sum over lifts of a
residue modulo $m$ vanishes for every proper divisor. Thus
$\tau(\psi)=\mu(v)\xi(v)\tau(\xi)$, with $\mu$ the M\"obius function.
This includes $(v,m)>1$, when both sides vanish.
As $v\le r<y$, all its divisors are $y$-smooth. Inclusion--exclusion
in the associated logarithmic sum now gives
\[
 \sum_{k\mid v}\frac{\mu(k)f(k)}k H_f(T/(dk);y).
\]
Here $T\ge J'\ge r$. Each cutoff may be changed to $T$ for a cost
$O(1+\log r)$ before weights, since $dk\le r$. With $|b_s(\psi)|\le2$
the total error is $\ll(1+\log r)\sum_{d,k\le r}1/(dk)\ll(1+\log r)^3$.
Extracting $2\overline{\xi(a)}\tau(\xi) H_f(T;y)/\ph(m)$ leaves
\[
 \sum_{dv=l}\frac{\chi(d)}d\,
 \frac{\ph(m)\mu(v)\xi(v)}{\ph(mv)}
 \prod_{p\mid v}(1-f(p)/p).
\]
This is multiplicative in $l$. At $p^k$ the $v=1$ term is $\chi(p)^k/p^k$.
If $p\nmid m$, the $v=p$ term subtracts
$\chi(p)^{k-1}\xi(p)(1-f(p)/p)/(p^{k-1}(p-1))$.
The sum of these terms is \eqref{eq:local}, since
$\xi(p)f(p)=\chi(p)$ for $p\nmid m$. Conjugation and the Fourier
prefactor give \eqref{eq:arc}. If no lift occurs only the error
remains. Here $(\log y)^{3/4}A^4=o((\log y)^{4/5})$.
\end{proof}

\subsection{Two bounds at a prescribed scale}\label{sec:population}

Here we use two counting results of Dong and Wang with different
parameters. We prescribe values at primes up to $Z$ and discard
characters for which the truncation at a slightly larger $y$ fails.
The two counts can be compared before imposing a condition on the
maximum. For $u$ sufficiently large set
\[
 \mathcal E(u)=\frac{\log_2 u}{u},
 \qquad\text{so that}\quad \Delta(V)=\mathcal E(\ell).
\]

\begin{lemma}\label{lem:population}
Fix $0<s<1$. Suppose $Z\to\infty$ and $Z\le(\log Q)^s$. Put
\[
 d=\log Z,\quad H=\log d,\quad P_Z=\cP(\exp Z),\quad
 U=Zd^2,\quad y=U(\log U)^{100}.
\]
Every $\chi\in\F_3(Q)$ admissible at $y$ satisfies
\begin{equation}\label{eq:popupper}
 M(\chi)\le P_Z\bigl(1+O(\mathcal E(H))\bigr).
\end{equation}
For some constants $C_1,C_2>0$, at least $Q\exp(-C_1 Z/d)$
admissible characters of conductor in $(Q/2,Q]$ satisfy
\begin{equation}\label{eq:poplower}
 M(\chi)\ge P_Z(1-C_2/H).
\end{equation}
\end{lemma}

\begin{proof}
We have $U=o(\log Q/(\log_2 Q)^2)$, $y<\sqrt Q$,
$\log y=d+O(H)$ and $A=\log_2 y=H+O(H/d)$.
The definition of $\cP$ and Lemma~\ref{lem:order} show that an
optimizer at $\exp y$ has conductor at most $A^2\le d^7$, hence
is eligible at $\exp Z$. By monotonicity, Mertens' theorem and
\eqref{eq:bounds},
\begin{equation}\label{eq:twoscales}
 1\le\frac{\cP(\exp y)}{P_Z}
 \le\prod_{Z<p\le y}(1-1/p)^{-1}=1+O(H/d),\qquad
 \frac{(\log y)^{4/5}}{P_Z}\ll d^{4/5-\beta} H^{1/4}=o(H^{-1}).
\end{equation}
For the product we used Mertens' formula
$\prod_{p\le x}(1-1/p)^{-1}=\ee^\gamma\log x\,(1+O(1/\log x))$
at $x=y,Z$, with $\log y=d+O(H)$. The last estimate uses $\beta>4/5$.

\smallskip\noindent\proofstep{Upper bound.}
It suffices to consider $M(\chi)\ge P_Z/2$. Apply Lemma~\ref{lem:arc}
with $J'=J_y$ at a maximizing point. The error is $o(P_Z)$,
so an odd twist is selected with $m\mid r$. The coarse estimate
\eqref{eq:coarse} and $|C(r/m)|\le\rho\le2$ give
$K_\xi(y)\gg P_Z\asymp\cP(\exp y)$. As $m\le J_y$, Lemma~\ref{lem:order}
gives $h^2\gg A/\log_2 A$ and $m\le A^2$. In particular
$\epsy=(\log y)^{-1/12}+h^{-2}\ll(\log_2 A)/A\asymp\mathcal E(H)$.
Proposition~\ref{prop:stab} now gives
\[
 M(\chi)\le K_\xi(y)(1+O(\epsy))+O((\log y)^{4/5}),
\]
which proves \eqref{eq:popupper} by \eqref{eq:twoscales}.

\smallskip\noindent\proofstep{Prescribing the small primes.}
Choose $(m,\xi)$ attaining $P_Z$. Now $m\le H^2<\sqrt Z$ by
Lemma~\ref{lem:order} at $Z$. Choose $\zeta_p\in\mu_3$ attaining
$U_p(\xi(p))$ for $p\le Z$, $p\nmid m$, and arbitrary cubic roots
for $p\mid m$. The prescriptions in \cite[Proposition 14]{DW}
require the value one at $3$. We implement the adjustment from
\cite[Section 10, p.~26]{DW} before applying that proposition.

There is a prime $p_0\in(\sqrt Z,Z]$ and a character $\lambda$
of order three modulo $p_0$ with $\lambda(3)=\zeta_3$.
Indeed $3$ is not a cube in $K=\mathbb Q(\ee^{2\pi\ii/3})$,
since $X^3-3$ is irreducible over $\mathbb Q$.
In the cyclic extension $K(\sqrt[3]3)/K$ take the automorphism
sending $\sqrt[3]3$ to $\zeta_3\sqrt[3]3$. Chebotarev's theorem
gives $\gg Z/\log Z$ unramified prime ideals of norm at most $Z$
with this Frobenius. Those of degree greater than one or of norm
at most $\sqrt Z$ number $O(\sqrt Z)$. At a remaining ideal of
norm $p_0$, reduction identifies $\mu_3$ with the cubic roots in
$\mathbb F_{p_0}$. Since $p_0\equiv1\bmod 3$, the character given by reducing
$n^{(p_0-1)/3}$ and lifting to $\mu_3$ has the required value at $3$
by the Frobenius congruence. Fix this prime and character.

In the notation of \cite[Proposition 14]{DW}, take
\[
 g=3,\qquad \ph(g)=2,\qquad X=Q/(2p_0),\qquad
 y_{\rm DW}=Z,\qquad v=1,\qquad b_p=0 .
\]
In fact $\log X\sim\log Q$, so $Z\le(\log X)/8$ eventually.
The conditions on prime divisors of $v$ are empty. Prescribe
$\zeta_p\overline{\lambda(p)}$ for $p\le Z$ other than $3,p_0$,
and one at $3$ and $p_0$. All are cubic roots of unity.
Writing $\pi(Z)$ for the prime counting function, this gives
$\gg X3^{-\pi(Z)}/\log Z$ primitive cubic characters $\chi_*$
of squarefree conductor in $(X,2X]$. Their values through $Z$
are nonzero. Hence $\chi=\chi_*\lambda$ has squarefree conductor
in $(Q/2,Q]$, is primitive of order three, and the map
$\chi_*\mapsto\chi$ is injective by the uniqueness of local
components. We have $\chi(p)=\zeta_p$ for every $p\le Z$ other
than $p_0$, and $\chi(p_0)=0$.

For some $C>0$ the count just obtained is at least
\[
 Q\exp(-CZ/d),
\]
since $\pi(Z)\ll Z/d$ and $\log p_0\le d$. Meanwhile
\eqref{eq:badcount} is $o(Q\exp(-CZ/d))$, using $U=Zd^2$ and
$Z=o(\log Q)$. Thus at least $Q\exp(-C_1 Z/d)$ of these
characters are admissible for a larger constant $C_1$.

\smallskip\noindent\proofstep{Evaluation at a centre.}
For each remaining character put $f=\chi\xbf$.
If $2\mid m$, then $f(2)=0$, $\rho=1$, and $E_\xi(Z)$ omits the prime $2$.
If $2\nmid m$, our choice at $2$ realizes $U_2(\xi(2))$ with numerator $\rho$.
The local factors of $\rho|G_f(Z)|$ and $E_\xi(Z)$ agree except
at $p_0>m$, where $\chi(p_0)=0$. Thus
\[
 \rho|G_f(Z)|=E_\xi(Z)/U_{p_0}(\xi(p_0)),\qquad
 \rho|G_f(y)|=E_\xi(Z)(1+O(H/d)).
\]
Indeed the missing factor costs $O(Z^{-1/2})$ in the logarithm,
and the logarithmic cost on $(Z,y]$ is bounded in absolute value by
$\sum_{Z<p\le y}(1/p+O(1/p^2))\ll H/d$.
Consequently, using $m\le H^2$ and \eqref{eq:bounds},
\[
 \Rea\sum_{p\le y}\frac{f(p)}p
 =\log |G_f(y)|+O(1)
 =\beta H+O(\log H)>\tfrac34 A.
\]
Thus $t=0$ already witnesses \eqref{eq:select} for $\xi$.
Take $l=2$ if $m$ is odd and $|1-f(2)|>1$, and $l=1$ otherwise.
Then $|C(l)|=\rho$. Apply \eqref{eq:arc} at $1/(ml)$ with
$ml\le J'=J_y$ and $T=q$. Rankin's bound gives
\begin{equation}\label{eq:rankin}
 |H_f(q;y)-G_f(y)|\ll(\log y)\exp(-\log q/\log y)=o(1).
\end{equation}
Indeed the Euler product with exponent $1-1/\log y$ is
$O(\log y)$ by Mertens' theorem, since the change in its logarithm
is $O(\sum_{p\le y}(\log p)/(p\log y))=O(1)$.
As $\sqrt m/\ph(m)\ll1$, we obtain
\[
 M(\chi)\ge P_Z(1-O(H/d))-O((\log y)^{4/5}).
\]
Equation~\eqref{eq:twoscales} proves \eqref{eq:poplower}.
\end{proof}

\smallskip\noindent\proofstep{Comparison with the single-cutoff proof.}
For the characters with $M(\chi)\ge P_Z/2$ considered in the upper bound,
Lemma~\ref{lem:order} gives
$h\gg\sqrt{A/\log_2 A}$, so $h>\log_3 y$ eventually. To compare
the rates, we track the estimates in \cite[proof of Proposition 6,
pp.~10--11]{DW}.
For $T\le y^{1/A}$, \eqref{eq:coarse} and \eqref{eq:ratio} give
$|a_T|\ll A^{-\widetilde a_h}=o(1)$, which is eventually less than one.
For larger $T$ use their $z=y^{1/A^{10}}$ and their intervals $I$ for
$\log p$. By \eqref{eq:sw}, \eqref{eq:ratio} and $\widetilde a_h=\beta+O(h^{-2})$,
the exponent in their rotated bound satisfies
\[
 \sum_I\ab{\sum_{\log p\in I}\frac{f(p)}p}
 \le \log\frac{E_\xi(y)}{E_\xi(z)}
       +O\!\left(\frac{\log A}{h^2}+(\log z)^{-2}\right).
\]
Here the errors at the interval endpoints sum to $O((\log z)^{-2})$.
After normalization, the boundary error in their (19) is
$O(A^{3-10\widetilde a_h})=O(A^{-2})$ and the completion costs at most
$O(A^{10}(\log z)\exp(-A^2))$. The additive $o(1)$ in their large-prime
sum is multiplied by $O(A^{-10\widetilde a_h})$. Consequently
\[
 \sup_T|a_T|\le 1+O(A^{-2}+h^{-2}\log A)
             = 1+O\big((\log H)\mathcal E(H)\big).
\]
With the available order bound this calculation leaves an extra
factor $\log H$ in the error in \eqref{eq:popupper}. Retaining the
cutoff and using the cancellation in \eqref{eq:major} removes that
factor and gives control of the mass between arbitrary cutoffs.

\subsection{Quantitative calibration of the upper tail}

\begin{lemma}\label{lem:cal}
In \eqref{eq:genrange}, $0<\Phi_Q(V)<1$ eventually. For some
$\eta'>0$ depending only on $\eta$, we have
\begin{equation}\label{eq:cal}\resultink
 \begin{aligned}
  V&=\cP(1/\Phi_Q(V))\bigl(1+O(\Delta(V))\bigr),\\
  D&\to\infty,\qquad D\le(1-\eta')\log_2 Q,\qquad
  \log D=\ell/\beta+O(\log\ell).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
First take $U=V$ in \eqref{eq:badcount}, which is permissible since
$V\ll\log_2 Q$ by \eqref{eq:bounds}. On the admissible set,
the first Fourier formula in the proof of Lemma~\ref{lem:arc}
and Mertens' theorem give
\[
 M(\chi)\ll\prod_{p\le U(\log U)^{100}}(1-1/p)^{-1}
 \ll\log V=o(V)
\]
eventually. Thus $\Phi_Q(V)\le o(\ee^{-V})+O(Q^{-1/2})\to0$.

Choose $s\in(0,1)$ with $s^\beta>1-\eta$ and set $Z_0=(\log Q)^s$.
Since $\exp Z_0\le Q$ and $\log_2(\exp Z_0)/\log_2 Q=s$,
\eqref{eq:regular} gives $P_{Z_0}/\cP(Q)\to s^\beta$. Thus every
example in \eqref{eq:poplower} at $Z_0$ strictly exceeds $V$ eventually.
It follows that $0<\Phi_Q(V)<1$, $R\to\infty$ and
\[
 R\le C_1 Z_0/\log Z_0+O(1)\le Z_0.
\]
In particular $D\le s\log_2 Q$, giving $\eta'=1-s$.

We can now use Lemma~\ref{lem:population} at the deterministic
parameter $Z=R$, without assuming any asymptotic for $V/P_R$.
Here $d=D$ and $H=\log D$. The lower count in that lemma divided by
$\#\T_Q(V)$ is $\gg\exp(R-C_1R/D)\to\infty$. At least one such
example has $M(\chi)\le V$. In the other direction, with $U=RD^2$
the bound in \eqref{eq:badcount} is $o(Q\ee^{-R})$, since $U/R=D^2\to\infty$
and $R=o(\log Q)$. At least one admissible character thus has
$M(\chi)>V$. These two comparisons give
\[
 1-C_2/H\le V/P_R\le 1+O(\mathcal E(H)).
\]
Since $P_R=\cP(1/\Phi_Q(V))$, taking logarithms in \eqref{eq:bounds}
gives $\ell=\beta H+O(\log H)$. Thus $\mathcal E(H)\asymp\Delta(V)$,
as required.
\end{proof}
\clearpage
\section{Proof of the profile and its consequences}\label{sec:apply}
Throughout this section $H=\log D$ and $\Delta=\Delta(V)$ as in
\eqref{eq:calerr}. All estimates are uniform in the retained characters.
\subsection{Near equality at a maximizing point}

\begin{proof}[\color{Rust}Proof of Theorem~\ref{th:main}]
Take
\begin{equation}\label{eq:chooseU}
 U=RD^2,\qquad y=U(\log U)^{100},\qquad A=\log_2 y .
\end{equation}
By Lemma~\ref{lem:cal},
\[
 \frac{U(\log_2 Q)^2}{\log Q}
 \ll (\log Q)^{-\eta'}(\log_2 Q)^4=o(1),\qquad
 \log y=D+O(\log D),\qquad A=H+O(H/D).
\]
In particular $J\le J_y$, $J\asymp(\log y)^6$ and $A\sim\ell/\beta$.
Take $\T_Q^*(V)$ to be the members of $\T_Q(V)$ admissible at this $y$.
For sufficiently large parameters $R\le U/2$ and $U\le(\log Q)/4$.
Both terms in \eqref{eq:exceptional} are therefore $O(\exp(-U/2))$.
This proves \eqref{eq:except}. On the retained set $q\ge\sqrt Q>y$.

By \eqref{eq:twoscales} with $Z=R$ and the two-sided comparison
in Lemma~\ref{lem:cal},
\begin{equation}\label{eq:align}
 \frac{\cP(\exp y)}V=1+O(\Delta),\qquad
 \frac{(\log y)^{4/5}}{V}\ll D^{4/5-\beta} H^{1/4}\ll H^{-1}\ll\Delta .
\end{equation}

Fix $\chi$ on this set, take a maximizing point $\alpha_*$ and use any
approximation $a_*/r_*$ in \eqref{eq:dir}. Denote the resulting cutoff
by $T_*$. Lemma~\ref{lem:arc} and $M(\chi)>V$ show that there is a
selected odd character with $m\mid r_*$. Lemma~\ref{lem:unique} makes it
independent of the point and the choice of fraction. By \eqref{eq:coarse}
and $|C(l)|\le\rho\le2$ we have $K_\xi(y)\gg V$.
Since $m\le J_y\le(\log y)^7$, $K_\xi(y)\le\cP(\exp y)$.
Lemma~\ref{lem:order} with $L_0=(\log_2 A)^\delta$ therefore gives
\eqref{eq:hmain}. This preliminary step used only the coarse estimate,
so no lower bound for $h$ was assumed in deriving it. Now
\[
 \epsy\ll (\log y)^{-1/12}+\frac{\log_2 A}{A}\ll\Delta
\]
by $h^2\gg A/\log_2 A$ and $A\sim H\sim\ell/\beta$.

Use the notation $a_T$ of Proposition~\ref{prop:stab}.
Taking absolute values in \eqref{eq:arc} gives
\begin{equation}\label{eq:squeeze}
 1<\frac{M(\chi)}{V}=
 \frac{K_\xi(y)}{V}\,\frac{|C(r_*/m)|}{\rho}\,|a_{T_*}|+O(\Delta).
\end{equation}
The three nonnegative factors are bounded above by $1+O(\Delta)$, $1$,
and $1+O(\Delta)$ respectively, by \eqref{eq:align}, \eqref{eq:local}
and \eqref{eq:disks}. Since their product is at least $1-O(\Delta)$,
each is at least $1-O(\Delta)$. In particular
\begin{equation}\label{eq:equal}
 \frac{M(\chi)}V,\quad \frac{K_\xi(y)}V,\quad
 \frac{|C(r_*/m)|}{\rho},\quad |a_{T_*}|
 \quad\text{are all }1+O(\Delta).
\end{equation}
This holds at \emph{every} maximizing point and for all choices of its
approximant. In Proposition~\ref{prop:stab} we now have $d_*\ll\Delta$.
It follows that $1-|a_\infty|\ll\Delta$, $\log T_*/\log y\to\infty$ and
\begin{equation}\label{eq:G}\resultink
 \begin{aligned}
 M(\chi)&=\frac{\rho\sqrt m}{\pi\ph(m)}|G_f(y)|\,(1+O(\Delta)),\\
 \frac{H_f(T;y)}{G_f(y)}
   &=F_\beta\!\left(\frac{\log T}{\log y}\right)+O(\sqrt\Delta),\\
 \frac{|H_f(T;y)|}{|G_f(y)|}
   &=F_\beta\!\left(\frac{\log T}{\log y}\right)+O(\Delta)
                  \qquad(1\le T\le\infty).
 \end{aligned}
\end{equation}
Apply \eqref{eq:arc} at any $\alpha$. If $m\nmid r$, division by $M(\chi)$
gives $O(\Delta)$ by \eqref{eq:align}. Otherwise put
$\omega_\chi=\Omega_{\chi,\xi}\overline{G_f(y)}/|G_f(y)|$.
After normalization the main term is
\[
 \omega_\chi\,\xi(a)\,\frac{\overline{C(r/m)}}{\rho}\,
 \overline{\left(\frac{H_f(T;y)}{G_f(y)}\right)}\bigl(1+O(\Delta)\bigr).
\]
Since $|C(r/m)|/\rho\le1$, the complex estimate in \eqref{eq:G}
gives \eqref{eq:complex} at scale $\log y$. For \eqref{eq:modulus}, take the
modulus first and use the last line of \eqref{eq:G}. In both cases changing
$\log y$ to $D$ in the argument of $F_\beta$ costs at most
$\beta|\log((\log y)/D)|\ll H/D=o(\Delta)$ by \eqref{eq:delay}
for $1<T<\infty$, and costs nothing at either endpoint.

Finally $m\le J$ by \eqref{eq:hmain}. Replacing $y$ by $R$ in \emph{any}
prime sum with coefficients of modulus at most one and weight $1/p$ costs
$\ll H/D$ by the same product estimate. Expanding $\log|G_f(y)|$ and using
\eqref{eq:G} gives
\[
 \Rea\sum_{p\le R}\frac{f(p)}p
 =\log|G_f(y)|+O(1)=\ell+O(\log m)
 =\beta H+O(\log H)=(\beta+o(1))\log_2 R.
\]
This proves \eqref{eq:intrinsic} since $\beta>4/5$.
Conversely every candidate in \eqref{eq:intrinsic} has correlation
at least $(4/5)H-O(H/D)>(3/4)A$ at $y$ with $t=0$.
Lemma~\ref{lem:unique} gives uniqueness. The exceptional set depended only
on \eqref{eq:rough}, which is uniform in $\alpha$.
\end{proof}

\subsection{The maximizing denominator and the distance to its centre}
\label{sec:location}

At $c_*=1+\log\beta$ the leading terms cancel in the comparison
with $\Delta(V)$. We therefore record a more precise expansion at
the argument needed in \eqref{eq:location}. Both estimates follow
from the sharper tail formula of \cite[Theorem 2]{AKZ} with
L\'evy density $\beta/v$ on $(0,1]$. We give a direct proof.

\begin{lemma}[Logarithmic Dickman tail]\label{lem:dickman-tail}
\begin{subequations}\label{eq:dickman-tail}
As $u\to\infty$,
\begin{equation}\label{eq:tail-basic}
 -\log(1-F_\beta(u))
 =u\bigl(\log u+\log_2 u-1-\log\beta+o(1)\bigr).
\end{equation}
More precisely, as $w\to\infty$, put $S=\log w-1-\log\beta$. Then
\begin{equation}\label{eq:tail-endpoint}\resultink
 -\log\bigl(1-F_\beta(w/S)\bigr)
 =w-\frac{w}{2S^3}+O\!\left(\frac{w}{S^4}\right).
\end{equation}
\end{subequations}
\end{lemma}

\begin{proof}
Let $X$ be the sum of the points in Section~\ref{sec:law}.
The Poisson exponential formula, first on $[a,1]$ and then by monotone
convergence as $a\downarrow0$, gives for real $t>0$
\[
 K(t)=\log\E\ee^{tX}=\beta\int_0^1\frac{\ee^{tv}-1}{v}\,\dd v,
 \qquad K'(t)=\beta\,\frac{\ee^t-1}{t},\qquad
 0<K''(t)=\beta\int_0^1 v\ee^{tv}\,\dd v\le K'(t).
\]
Here $(\ee^{tv}-1)/v\le t\ee^t$, and differentiation under the integral
is justified uniformly on compact intervals of $t\ge0$.
Since $K''>0$, $K'(0)=\beta$ and $K'(t)\to\infty$ as $t\to\infty$,
there is a unique $t>0$ with $K'(t)=u+u^{2/3}$ for all sufficiently
large $u$, and $t\to\infty$ with $u$. Thus
\[
 t-\log t=\log u-\log\beta+\log(1+u^{-1/3})-\log(1-\ee^{-t})
         =\log u-\log\beta+o(1).
\]
This first gives $t\sim\log u$ and then
$t=\log u+\log_2u-\log\beta+o(1)$.
By l'H\^opital's rule $K(t)\sim\beta\ee^t/t\sim u$.

Under $\dd\Prob_t=\exp(tX-K(t))\,\dd\Prob$, the mean of $X$ is
$K'(t)$ and its variance is $K''(t)$. For $A=\{u<X<u+2u^{2/3}\}$,
Chebyshev's inequality gives
$\Prob_t(A^c)\le (u+u^{2/3})u^{-4/3}=:\eta_u$.
On $A$ we have $\ee^{K(t)-tX}\ge\ee^{K(t)-t(u+2u^{2/3})}$.
Changing back to the original measure on $A$ and applying Markov's
inequality to $\ee^{tX}$ for the upper bound, we get
\[
 (1-\eta_u)\,\ee^{K(t)-t(u+2u^{2/3})}
 \le 1-F_\beta(u)\le \ee^{K(t)-tu}.
\]
Taking logarithms gives
\[
 -\log(1-F_\beta(u))=tu-K(t)+O(tu^{2/3}+u^{-1/3}).
\]
As $tu^{2/3}=o(u)$, the estimates for $t$ and $K(t)$ prove \eqref{eq:tail-basic}.

\smallskip\noindent\proofstep{The endpoint expansion.}
Take $u=w/S$. Since $w=\beta\ee^{S+1}$ and
$\beta\ee^t=t(u+u^{2/3})+\beta$, we have
\[
 t=S+1+\log(t/S)+O(u^{-1/3}).
\]
For $t^\circ=S+1+1/S+1/(2S^2)$ we have
$\log(t^\circ/S)=1/S+1/(2S^2)+O(S^{-3})$. Thus the residual in
this equation is $O(S^{-3})$, since $u^{-1/3}=o(S^{-3})$.
Both $t$ and $t^\circ$ tend to infinity, and the derivative of
$x-\log x$ is at least $1/2$ for $x\ge2$. The mean value theorem gives
\[
 t=S+1+\frac1S+\frac1{2S^2}+O(S^{-3}).
\]

Split $K(t)=\beta\int_0^t(\ee^x-1)\,\dd x/x$ at $t/2$.
The first part is $O(t\ee^{t/2})$, and the contribution of $-1/x$
on $[t/2,t]$ is $O(1)$. Integrating $\ee^x/x$ by parts three times
on this interval leaves an integral of size $O(\ee^t/t^4)$. Hence
\[
 K(t)=\frac{\beta\ee^t}{t}
    \left(1+\frac1t+\frac2{t^2}+O(t^{-3})\right).
\]
Using $\beta\ee^t/(tu)=1+u^{-1/3}+\beta/(tu)$ and
$1/t=1/S-1/S^2+O(S^{-3})$, we obtain
\[
 \frac{K(t)}u=1+\frac1S+\frac1{S^2}+O(S^{-3}),\qquad
 t-\frac{K(t)}u=S-\frac1{2S^2}+O(S^{-3}).
\]
Now $tu^{2/3}S^4/w\ll S^{13/3}w^{-1/3}=o(1)$. Multiplying by
$u=w/S$ and applying the logarithmic estimate above proves \eqref{eq:tail-endpoint}.
\end{proof}

\begin{proof}[\color{Rust}Proof of Corollary~\ref{cor:den}]
The proof of Theorem~\ref{th:main} gives $1-|a_\infty|\ll\Delta$.
Together with \eqref{eq:localbound} this yields
\begin{equation}\label{eq:localnear}
 1-O(\Delta)\le
 \prod_{\substack{p\le y\\p\nmid m}}
 \frac{A_p(f(p))}{|1-f(p)/p|\,U_p(\xi(p))}\le1.
\end{equation}
Each factor lies in $(0,1]$, so each is at least $1-O(\Delta)$,
uniformly in the prime. The restriction $(q,3)=1$ and the oddness of $q$ ensure
$|\chi(2)|=|\chi(3)|=1$.

For $p\mid m$ or $p\ge5$, \eqref{eq:local} gives $|C(p^k)|\le1/2$.
If $3\nmid m$, the best rotation at $3$ has real part at least $1/2$.
Since $|1-z/3|^{-1}$ on the unit circle is strictly increasing as a
function of $\Rea z$, \eqref{eq:localnear} gives
$\Rea f(3)\ge1/2-o(1)$. Hence $|C(3)|=|1-f(3)|/2\le1/2+o(1)$.
Successive powers decrease by a factor $1/3$.
At $2$, if $2\mid m$ the factor has modulus $2^{-k}$. Otherwise
$|C(2^k)|=2^{1-k}|1-f(2)|$.
By \eqref{eq:equal} and multiplicativity the only remaining possibilities
are $r_*/m=1$ and, for odd $m$, $r_*/m=2$.

Suppose $m$ is odd. For $t=\Rea f(2)$ the local expression at $2$ is
\[
 g(t)=\frac{\max\{1,\sqrt{2-2t}\}}{\sqrt{5/4-t}}.
\]
Among the three rotations one has real part at most $-1/2$.
On $[-1,-1/2]$, $g(t)^2=(2-2t)/(5/4-t)$ is decreasing and is at least
$12/7$. Hence $g(t)^2\ge12/7-O(\Delta)$ by \eqref{eq:localnear}.
Solving on the two sides of $t=1/2$ gives
$t\le-1/2+O(\Delta)$ or $t\ge2/3-O(\Delta)$.
Thus $|1-f(2)|$ stays a fixed distance from one. Comparing $|C(1)|=1$
and $|C(2)|=|1-f(2)|$ in \eqref{eq:equal} forces \eqref{eq:den} for $r_*$.

\smallskip\noindent\proofstep{Distance from the centre.}
Set $u_*=\log T_*/D$, $w=\log_2 V$ and $s=\log w=\log_3 V$.
At a maximizing point, \eqref{eq:modulus} and $|C(r_*/m)|\le\rho$ imply
\[
 1-F_\beta(u_*)\ll\Delta(V)=s\ee^{-w}.
\]
Set $S=s-c_*$ and $u=w/S$. By \eqref{eq:tail-endpoint},
\[
 \log\frac{1-F_\beta(u)}{\Delta(V)}
 =\frac{w}{2S^3}+O\!\left(\frac{w}{S^4}\right)-\log s
 \sim\frac{w}{2S^3}\longrightarrow+\infty ,
\]
since $\log s=o(w/S^3)$. By monotonicity, $u_*>u$ eventually,
uniformly in the retained characters and their maximizing points.
Even if $T_*=q$, we have $|r_*\alpha_*-a_*|\le T_*^{-1}\le\exp(-Du)$.
This proves \eqref{eq:location} for $a_*/r_*$. For $0<c\le c_*$,
the claimed variant follows from $w/(s-c)\le u$.

Finally $\log B=V/\ell=o(D)$ and $\log J=O(\ell)=o(\log B)$ by
\eqref{eq:bounds} and \eqref{eq:cal}. Since $u\to\infty$, this
fraction qualifies at level $B$. Any other qualifying reduced $a/b$ satisfies
\[
 |a_* b-a r_*|\le B\exp(-Du)+J/B=o(1).
\]
The integer on the left vanishes, proving uniqueness.
\end{proof}

\smallskip\noindent\proofstep{The quantile at this error scale.}
In fact, with $w,s,S$ as above, for every fixed $C>0$,
\[
 F_\beta^{-1}(1-C\Delta(V))=\frac wS+
 \left(\frac12+o(1)\right)\frac{w}{S^4}.
\]
With $K$ as in the proof of Lemma~\ref{lem:dickman-tail}, let $K'(\lambda_x)=x$ and
$I(x)=x\lambda_x-K(\lambda_x)$ for $x>\beta$. Then
$I'(x)=\lambda_x\sim\log x$. Markov's inequality at $\lambda_x$
and the lower probability bound in Lemma~\ref{lem:dickman-tail}
at $K'(t)=x+x^{2/3}$ give
\[
 I(x)\le-\log(1-F_\beta(x))\le I(x)+O(x^{2/3}\log x),
\]
since $tx-K(t)\le I(x)$ by convexity. For fixed $a\in\mathbb R$ put
$x_a=w/S+aw/S^4$. Between $x_0$ and $x_a$ we have $I'(x)\sim S$
uniformly. By \eqref{eq:tail-endpoint} and the mean value theorem,
\[
 \log\frac{1-F_\beta(x_a)}{\Delta(V)}
 =\left(\frac12-a+o(1)\right)\frac{w}{S^3}.
\]
Taking $a=1/2\pm\varepsilon$ proves the quantile expansion.
In particular, for every fixed $a<1/2$ one may replace $w/S$
in the exponent of \eqref{eq:location} by $x_a$. This argument
gives only an upper bound on the distance of a maximizing point
from its centre.

\subsection{An exact projection at the rational centres}\label{sec:projection}

\begin{proof}[\color{Rust}Proof of Corollary~\ref{cor:L}]
Extend $S_\chi$ periodically. We first record the fixed-character limit
of the Fej\'er argument in \cite[Section 10, pp.~26--27]{DW}.
Let $s=0$ or, when $m$ is odd, also $s=1$, and define
$\lambda_0=1$, $\lambda_1=f(2)-1$. For $q>2m$,
\begin{equation}\label{eq:projection}\resultink
 \frac{1}{\ph(m)}\sum_{a\bmod m}\overline{\xi(a)}\,
 S_\chi(a/m+s/2)=
 \Omega_{\chi,\xi}\frac{\sqrt m}{\pi\ph(m)}
      \overline{\lambda_s L(1,f)} .
\end{equation}
To justify the pointwise limit, each sampling point carrying nonzero
weight has reduced denominator $m$ or $2m$, strictly less than $q$.
A jump at $n/q$ requires $(n,q)=1$, hence reduced denominator $q$.
The sampling points are therefore continuity points even when $m\mid q$.

For completeness, the Fourier coefficient at $n\ne0$ of $S_\chi$ is
$\tau(\chi)\overline{\chi(n)}/(2\pi\ii n\sqrt q)$ by integration
and evenness of $\chi$. Average its Fej\'er sums against
$\overline{\xi(a)}$. The constant term vanishes and
$\sum_{a\bmod m}\overline{\xi(a)}e(na/m)=\xi(n)\tau(\bar\xi)$.
The two frequencies $n,-n$ give equal contributions because $\xi$ is odd.
Using $\tau(\bar\xi)=-\overline{\tau(\xi)}$ yields the factor
$\Omega_{\chi,\xi}$ with the stated sign. The remaining series before
conjugation is $\sum_{n\ge1}(-1)^{sn}f(n)/n$. For $s=0$ it converges
by periodicity and oddness. For $s=1$ take twice the even part of the $s=0$ series minus
the full sum to obtain $(f(2)-1)L(1,f)$. Ordinary convergence implies
convergence of the triangularly weighted sums to the same value.
This proves \eqref{eq:projection}. In particular
\[
 M(\chi)\ge\frac{\rho\sqrt m}{\pi\ph(m)}\,|L(1,f)|,
\]
since $\rho=1$ for even $m$. This lower bound alone requires no stability.

Now $q\ge\sqrt Q$ and $m\le J$ on our retained set. For $s=0$ apply
\eqref{eq:arc} at every reduced $a/m$, where $r=m$, $C(1)=1$ and $T=q$.
Averaging and comparing with \eqref{eq:projection} gives
\[
 \frac{\sqrt m}{\pi\ph(m)}\,|L(1,f)-H_f(q;y)|
 \ll(\log y)^{4/5}.
\]
By \eqref{eq:rankin}, $|G_f(y)-H_f(q;y)|=o(1)$ uniformly here.
As $\sqrt m/\ph(m)\ll1$, replacing $H_f(q;y)$ by $G_f(y)$ in the
preceding inequality costs $o(1)$. By \eqref{eq:equal}, \eqref{eq:G}
and $1\le\rho\le2$ we have
\[
 \frac{\sqrt m}{\pi\ph(m)}\,|G_f(y)|\asymp V.
\]
Dividing by this quantity and using \eqref{eq:align} gives
\[
 \left|\frac{L(1,f)}{G_f(y)}-1\right|
 \ll\frac{(\log y)^{4/5}}V\ll\Delta .
\]
This proves \eqref{eq:L} and allows the indicated change of phase
at cost $O(\Delta)$.
\end{proof}

Lamzouri and Nath \cite[Theorem 1.4]{LN} use
$m^{-1/2+O(\eps_0)}|L(1+\ii t_0,f)|$ in \eqref{eq:LNrange}. The argument
above establishes \eqref{eq:L} through the full product. It makes no
assertion that their minimizing shift $t_0$ vanishes.

\subsection{Superlevel sets}

\begin{proof}[\color{Rust}Proof of Corollary~\ref{cor:width}]
Write $\Delta=\Delta(V)$. By \eqref{eq:delay} and strict increase,
$F_\beta'(u_0)>0$. Since $F_\beta'$ is continuous on $(0,\infty)$,
we have $F_\beta'\ge c>0$ in a neighbourhood of $u_0$. Let $C_0\Delta$
bound the absolute error in \eqref{eq:modulus}. Choose a fixed
$K>C_0/c$ and set $u_\pm=u_0\pm K\Delta$. For sufficiently large $Q$,
\[
 F_\beta(u_-) + C_0\Delta<c_0<F_\beta(u_+)-C_0\Delta .
\]
For $\alpha\in E_\chi(c_0)$, every approximant in \eqref{eq:dir} has
$m\mid r$, since the other arcs have height $O(\Delta)$.
Then \eqref{eq:modulus} and $|C(r/m)|\le\rho$ give $\log T>u_-D$.
Thus $E_\chi(c_0)$ lies in the union of $|r\alpha-a|\le\exp(-u_-D)$
over $O(J^2)$ fractions.

Conversely take $b$ from \eqref{eq:den}. We have $b\le J$ and
$|C(b/m)|=\rho$. The interval $|b\alpha-1|\le\exp(-u_+D)$ is in
$[0,1]$ and admits $1/b$ in \eqref{eq:dir} since $\log J=o(D)$.
Throughout it $\log T\ge u_+D$ since $\log q/D\to\infty$. Therefore
\eqref{eq:modulus} puts the entire interval in $E_\chi(c_0)$, giving
\[
 2\ee^{-u_+D}/b\le\meas E_\chi(c_0)\ll J^2\ee^{-u_-D}.
\]
Taking logarithms proves \eqref{eq:width} since
$\log J\ll\log D=o(D\Delta)$ by $\log D\sim\ell/\beta$.
\end{proof}

For example, put $c_0=\ee^{-\gamma\beta}/\Gamma(1+\beta)$.
By \eqref{eq:delay}, the corresponding quantile is exactly one. Thus
$\meas E_\chi(c_0)=\exp(-D+O(D\Delta(V)))=R^{-1+O(\Delta(V))}$.
This logarithmic estimate leaves the multiplicative constant undetermined.

\section{The denominator with fewer exceptions}\label{sec:strong}

We return to the range of \cite[Theorem 1.4]{LN}. Fix a small $\eps_0>0$
and suppose
\begin{equation}\label{eq:LNrange}
 V\to\infty,\qquad V\le
 (\log_2 Q)^\beta(\log_3 Q)^{-1/4-\eps_0},\qquad
 X=V^{1/\beta}(\log V)^{1/(4\beta)}.
\end{equation}
To identify the auxiliary character, set
$Y_0=\exp(X(\log V)^{\eps_0/2})$. Take any minimizing pair $(\xi_0,t_0)$
for the real distance
\begin{equation}\label{eq:LNmin}
 \sum_{p\le Y_0}\frac{1-\Rea(\chi(p)\overline{\xi_0(p)}p^{-\ii t_0})}{p},
 \qquad \operatorname{cond}(\xi_0)<(\log Y_0)^{4/11},\quad
 t_0\in\mathbb R,\quad |t_0|\le(\log Y_0)^{-7/11},
\end{equation}
where $\xi_0$ is primitive. We place $p^{-\ii t_0}$ inside the real
part, as in \cite[(4.1)--(4.2) and Section 7]{LN}. This corrects an
apparent typographical error in the display immediately before
Theorem~1.4 of the arXiv version of \cite{LN}, where the expression
as printed can be complex.

\begin{proposition}\label{prop:strong}
In the range \eqref{eq:LNrange} there is a set
$\mathcal S_Q(V)\subseteq\T_Q(V)$ such that
\[
 \frac{\#(\T_Q(V)\setminus\mathcal S_Q(V))}{\#\T_Q(V)}
 \ll \exp(-\exp X).
\]
For every $\chi\in\mathcal S_Q(V)\cup\T_Q^*(V)$ all minimizing pairs in
\eqref{eq:LNmin} have the same odd primitive character $\xi_0$.
On $\T_Q^*(V)$ this is the character of Theorem~\ref{th:main}.

For $\chi\in\mathcal S_Q(V)$ use $\xi=\xi_0$ in \eqref{eq:notation}. Then
\[
 \sqrt{\ell/\log_2\ell}\ll h\le m\ll\sqrt{\ell}(\log\ell)^{2\delta}.
\]
For every maximizing point $\alpha_*$ there is a unique reduced $a/b$
with $b\le B=\exp(V/\log V)$ and $|b\alpha_*-a|\le B^{-1}$.
Its denominator satisfies \eqref{eq:den}, and for some constant $C>0$,
\begin{equation}\label{eq:second-distance}
 |b\alpha_*-a|\le\exp\!\bigl(-(c_\beta-C\Delta(V))D\bigr),
 \qquad c_\beta=F_\beta(1)^{-1/\beta}>1 .
\end{equation}
On $\T_Q^*(V)$ the stronger bound \eqref{eq:location} holds with
$c_*=1+\log\beta$.
\end{proposition}

\begin{proof}
By \eqref{eq:LNrange} we have
$X\ll(\log_2 Q)(\log_3 Q)^{-\eps_0/\beta}=o(\log_2 Q)$.
Using $\log D\sim\ell/\beta$ in the lower estimate of
\eqref{eq:bounds} at $x=1/\Phi_Q(V)$ and applying \eqref{eq:cal} give
$D\ll X/(\log_3 V)^{\delta/\beta}=o(X)$. Take
\[
 U'=\exp(2X),\qquad y'=U'(\log U')^{100},\qquad A'=\log_2 y'.
\]
Then $U'=(\log Q)^{o(1)}$, $\log y'\sim2X$, and
\eqref{eq:exceptional} is $O(\exp(-\exp X))$, since
$R=\exp(o(X))$ and $\exp X=o(\log Q)$. Define
\[
 \mathcal S_Q(V)=\T_Q(V)\setminus\mathcal B_Q(U').
\]
Thus we retain precisely the members of the tail admissible at $y'$.
We work first with $\chi\in\mathcal S_Q(V)$ and denote the character
selected at $y'$ by $\xi$, using \eqref{eq:notation} and \eqref{eq:local}
with this choice until we identify it with $\xi_0$.

Apply Lemma~\ref{lem:arc} with $J'=J_{y'}$ at a maximizing point
$\alpha_*$ with approximation $a_*/r_*$ and cutoff $T_*$. We have
$V\asymp(\log y')^\beta(A')^{-1/4}$ and
$(\log y')^{4/5}=o(V)$. Thus the selected odd twist exists,
$m\mid r_*$, and \eqref{eq:coarse} gives $K_\xi(y')\gg V$.
Lemma~\ref{lem:order} with $L_0=1$ proves the claimed conductor bounds
and gives
\begin{equation}\label{eq:kernel}
 \ph(m)/h\le m/h\ll(\log A')^{2\delta}=o(\log m),
\end{equation}
since $2\delta<1$ and $\log m\sim\frac12\log A'$.

\smallskip\noindent\proofstep{Ruling out a tie.}
Let $p\in\{2,3\}$ with $p\nmid m$. If $\xi(p)^3=-1$, the class of $p^2$
lies in the kernel of $\xi^3$, of size $\ph(m)/h$. Thus
$m\mid p^{2\ph(m)/h}-1$, impossible by \eqref{eq:kernel} since the
right side is positive and smaller than $m$. Consequently
$|1-f(2)|=1$ at odd $m$ and $|1-f(3)|=2$ at $3\nmid m$ are both
excluded. Indeed either equality at the respective prime would imply
$f(p)^3=-1$.

For each $p\in\{2,3\}$ \emph{not dividing $m$}, $f(p)$ has order
dividing $3\ph(m)$, an integer divisible by six. Thus the angular distance
from each excluded sixth root of unity is at least $2\pi/(3\ph(m))$.
If $3\nmid m$, put $d_3=\operatorname{dist}(\arg f(3),\pi+2\pi\mathbb Z)$.
Then $1-|C(3)|=1-\cos(d_3/2)\gg m^{-2}$ and
$|C(3^k)|=3^{1-k}|C(3)|$ for $k\ge1$.
If $2\nmid m$, the only zeros of $|1-\ee^{\ii\theta}|-1$ are
$\theta=\pm\pi/3$ modulo $2\pi$, and both are simple. Hence
$\big||C(2)|-1\big|\gg1/m$ by the mean value theorem near the zeros
and compactness elsewhere. For $p\mid m$ the modulus of $C(p^k)$
is at most $1/p$. At $2\nmid m$, $|C(2^k)|\le\rho/2$ for $k\ge2$.
All primes $p\ge5$ have $|C(p^k)|\le1/2$.
Let $l_0=2$ in the first case of \eqref{eq:den} and $l_0=1$ otherwise.
Multiplicativity gives
\begin{equation}\label{eq:gap}
 |C(l_0)|=\rho,\qquad |C(l)|\le\rho(1-c_1/m^2)\quad(l\ne l_0)
\end{equation}
for an absolute $c_1>0$.

\smallskip\noindent\proofstep{Comparison with the same cutoff.}
Put $d=ml_0$. Since $d\le J'\le T_*$ eventually, the point
$\alpha'=1/d+1/(dT_*)\in[0,1]$ admits $1/d$ as an approximation with
cutoff exactly $T_*$, also when $T_*=q$. By Lemma~\ref{lem:unique} the
twist is the same at both points. Set
$P_*=\sqrt m\,|H_f(T_*;y')|/(\pi\ph(m))$. Then
$\rho P_*\ge M(\chi)-O((\log y')^{4/5})\ge V/2$ eventually.
If $r_*\ne d$, subtracting the two instances of \eqref{eq:arc} in
modulus gives
\[
 |S_\chi(\alpha')|-M(\chi)
 \ge c_1\rho P_*/m^2-O((\log y')^{4/5})>0
\]
by \eqref{eq:gap} and $m^2(\log y')^{4/5}=o(V)$. This contradicts
maximality.
Hence $r_*=d$.

\smallskip\noindent\proofstep{Distance at the larger truncation.}
We have $\log y'/D\to\infty$. If $T_*>y'$, this already gives
\eqref{eq:second-distance} for $a_*/r_*$. Otherwise put $z=\max(R,T_*)$.
Since $T_*\le z\le y'$, we have the exact identity
$H_f(T_*;y')=H_f(T_*;z)$. The conductor and order bounds just proved give
$m\le D^7\le(\log z)^7$ and
\[
 (\log z)^{-1/12}+h^{-2}\ll\Delta(V).
\]
Only the deterministic bound \eqref{eq:disks} is used at $z$, where
$\log T_*/\log z\le1$. We keep the character selected at $y'$ and
apply \eqref{eq:arc} at $y'$, so no new exceptional set is needed.
Taking absolute values and using $|C(r_*/m)|\le\rho$ gives
\[
 V<M(\chi)\le K_\xi(z)\bigl(F_\beta(1)+O(\Delta(V))\bigr)
                  +O((\log y')^{4/5}).
\]
The last error is $o(V\Delta(V))$ since $\log y'\sim2X$ and $\beta>4/5$.
As $m\le D^7$, the pair $(m,\xi)$ is eligible for $\cP(\exp R)$.
By \eqref{eq:ratio} with lower endpoint $R$, $\widetilde a_h\le\beta$ and
\eqref{eq:cal},
\[
 K_\xi(z)\le \cP(\exp R)
     \left(\frac{\log z}{D}\right)^\beta (1+O(D^{-3}))
 \le V\bigl(1+O(\Delta(V))\bigr)\left(\frac{\log z}{D}\right)^\beta .
\]
Dividing by $F_\beta(1)+O(\Delta(V))$, which is bounded away from zero,
gives $\log z/D\ge c_\beta-O(\Delta(V))>1$ eventually. Thus $z=T_*$,
and $|r_*\alpha_*-a_*|\le1/T_*$ gives \eqref{eq:second-distance}.
Since $\log B=o(D)$ and $\log J'=O(\ell)=o(\log B)$, the determinant
argument of Corollary~\ref{cor:den} proves existence and uniqueness at level $B$.

\smallskip\noindent\proofstep{Identifying the character.}
Take $y_*=y'$ on $\mathcal S_Q(V)$ or $y_*=y$ from \eqref{eq:chooseU}
on $\T_Q^*(V)$. In this paragraph $\xi$ denotes the character selected
at the chosen scale, with $f=\chi\xbf$ and $m=\operatorname{cond}(\xi)$.
In either case $A_*=\log_2 y_*=\ell/\beta+O(\log\ell)$
and $\log m=O(\log\ell)$.
At a maximizing point, use $|C(r/m)|\le2$ and
$\sqrt m/\ph(m)\le\sqrt2$ in \eqref{eq:arc}. The latter bound follows
prime by prime from $\ph(m)^2/m\ge1/2$. Thus \eqref{eq:coarse}
gives some $u\le y_*$ such that
\begin{equation}\label{eq:prefix}
 \ell-O(1)\le\Rea\sum_{p\le u}\frac{f(p)}p
              \le\beta\log_2 u+O(\log m).
\end{equation}
For the upper bound use Mertens' theorem up to $\exp m$ and, if necessary,
\eqref{eq:sw} beyond it with $\omega=1$ and $\widetilde a_h\le\beta$.
Thus $\log_2 u\ge A_*-O(\log\ell)$. Since
$\log_2 Y_0=\ell/\beta+O(\log\ell)$, replacing $u$ by $Y_0$ costs
$O(\log\ell)$ in \eqref{eq:prefix}. The pair $(\xi,0)$ is admissible
in \eqref{eq:LNmin} by the conductor bounds, so every minimizing pair
has correlation at least $(\beta-o(1))A_*$ at $Y_0$. Changing this
cutoff to $y_*$ again costs $O(\log\ell)$ by Mertens' theorem.
Its conductor is less than $(\log Y_0)^{4/11}<(\log y_*)^6$, and
$|t_0|\le1$. Since $\beta>3/4$, Lemma~\ref{lem:unique} identifies its
character with $\xi$. Thus on the intersection the two selections
coincide, without any inclusion assumption on the retained sets.
This argument leaves the minimizing shift undetermined.
\end{proof}

\section{A consequence of GRH}\label{sec:grh}

\begin{corollary}\label{cor:grh}
Assume the generalized Riemann hypothesis for Dirichlet $L$-functions.
For $\chi$ in the set of Theorem~\ref{th:main}, eventually
\[
 b=m=p^k,\qquad p\ge5,\qquad p\equiv2\pmod3,\qquad
 \ord(\xi)=\ord(\xi^3)=\ph(m).
\]
\end{corollary}
\begin{proof}
We use \cite[(32) and (41)]{DW} at the argument $\exp y$ of
\eqref{eq:align}. Put $w_m=(\log(3m))^2(1+\log_2(3m))^7$.
Here $m\to\infty$ and $m\le A^2$ by Lemma~\ref{lem:order}. Since
$\log w_m\ll\log_2 A$, their (32) gives
\[
 \frac{K_\xi(y) A^{1/4}}{(\log y)^\beta(\log_2 A)^\delta}
 \ll (A/m^2)^{1/4}\exp(-\kappa A/(2h^2)).
\]
The left side is at least $c_3-o(1)$ by \eqref{eq:equal},
\eqref{eq:align} and \eqref{eq:bounds}. Using $h\le m$ first forces
$m\asymp\sqrt A$, and the exponential then forces $h\asymp\sqrt A$.
In this range their (41) expresses the same left side as
\[
 (1+o(1))\sqrt{\frac hm}
 \prod_{\substack{p\le w_m\\p\nmid m}}(1-1/p)U_p(\xi(p))
 \cdot\frac{2^\delta\ee^\gamma}{\pi}
       \frac{A^{1/4}}{\sqrt h}\exp(-\kappa A/h^2).
\]
The last factor, including $2^\delta\ee^\gamma/\pi$, has maximum
$2^\delta c_3$ at $h^2=4\kappa A$. It follows that
\begin{equation}\label{eq:grh}\resultink
 \sqrt{\frac hm}\prod_{\substack{p\le w_m\\p\nmid m}}
 (1-1/p)U_p(\xi(p))\ge 2^{-\delta}-o(1).
\end{equation}
Each factor is at most one. Hence $h/m\ge2^{-2\delta}-o(1)>1/2$,
which implies $m$ odd and $h=\ph(m)$ since $h\mid\ph(m)$.
If $k_0=\ord(\xi)$ then $h=k_0/(3,k_0)$ and $k_0\mid\ph(m)$,
so $k_0=\ph(m)$ and $3\nmid\ph(m)$. A character of full order
identifies the unit group with a cyclic group, so $m$ is an odd prime
power. If its prime were $3$, we would have $m=3$ since
$3\mid\ph(3^k)$ for $k\ge2$. This contradicts $m\to\infty$.
Also $p\equiv1\bmod3$ is impossible since $p-1\mid\ph(m)$.
Finally, if $b=2m$, the local ratio at two in \eqref{eq:grh} equals
$|1-f(2)|/|2-f(2)|+o(1)$ by \eqref{eq:localnear}. This is at most
$2/3+o(1)$, contradicting \eqref{eq:grh}. Thus $b=m$.
\end{proof}

The optimization \eqref{eq:grh} is taken from the proof of
\cite[Proposition 15]{DW}. There, the characterization of equality in
the GRH bound involves $h/m\to1$. Here the fixed lower bound
$2^{-2\delta}-o(1)$ already suffices. This argument uses near equality
on the set of Theorem~\ref{th:main}, which Proposition~\ref{prop:strong}
alone does not supply.

\clearpage
\appendix
\section{A finite inverse for the double logarithm}\label{sec:inverse}

Lemma~\ref{lem:cal} suffices for the profile theorem. This appendix gives
an alternative way to compute its scale from the threshold alone.
Already \eqref{eq:regular} and \eqref{eq:cal} imply
\[
 D\sim\inf\{d\ge d_0:\cP(\exp(\exp d))\ge V\}
\]
for any sufficiently large fixed $d_0$. Indeed, test the defining condition
at $(1-\tau)D$ and $(1+\tau)D$ for fixed $0<\tau<1$ and then let
$\tau\downarrow0$. We now remove this implicit inversion. The Fourier
expansion into powers of a character has a precedent in
\cite[(11)--(13)]{Mangerel}. We keep the small prime factors exactly
and use the finite-order correction in \eqref{eq:ah}.

Put $\ell=\log V$ and $w=\sqrt\ell(\log\ell)^{2\delta}$. Define
\[
 c_j(h)=\frac1h\sum_{r=0}^{h-1}P(e(r/h))e(-jr/h)\quad(0\le j<h),
 \qquad B_w(\nu)=\ab{L(1,\nu)\prod_{p\le w}(1-\nu(p)/p)}
\]
for nonprincipal $\nu$ in the latter definition.
The coefficients $c_j(h)$ are real, $c_0(h)=\widetilde a_h$, and
$\sum_{j=0}^{h-1}|c_j(h)|\ll1$ by grouping the absolutely convergent
Fourier series of $P$ by residue class modulo $h$.
For odd primitive $\xi\bmod m$ set $h=\ord(\xi^3)$ as before. Put
\begin{equation}\label{eq:finite}
 \cC(V)=\max_{\substack{3\le m\le w,\ \xi\bmod m\ \mathrm{primitive,\ odd}\\
                         h\ge\ell^{1/3}}}
 \frac{K_\xi(w)}{(\log w)^\beta}
 \exp\left(-\frac{\pi^2\ell}{27h^2}\right)
 \prod_{j=1}^{h-1}B_w(\xi^{3j})^{c_j(h)} .
\end{equation}
All the powers of $\xi$ occurring in the last product are nonprincipal.
This expression is finite even if computed without an $L$-function routine.
For a nonprincipal character $\nu\bmod m$ one has
\[
 \widehat\nu(r)=\frac1m\sum_{a=1}^m\nu(a)e(-ar/m),\qquad
 L(1,\nu)=-\sum_{r=1}^{m-1}\widehat\nu(r)\Log(1-e(r/m)).
\]
Here $\Log$ denotes the principal logarithm. Expand $\nu(n)$ in its
finite Fourier series in $\sum_{n\ge1}\nu(n)t^n/n$ and let $t\uparrow1$.
The zero frequency vanishes and Abel's theorem gives the formula, including
for imprimitive characters.

\begin{proposition}[Auxiliary inversion]\label{prop:inverse}
Uniformly in \eqref{eq:genrange},
\begin{equation}\label{eq:inverse}\resultink
 D_Q(V)=(1+o(1))\left(\frac V{\cC(V)}\right)^{1/\beta}.
\end{equation}
For $V_1\le V_2$ at the same $Q$, both in that range, one has
\begin{equation}\label{eq:oneway}
 \frac{D_Q(V_1)}{D_Q(V_2)}
 \le(1+o(1))\left(\frac{V_1}{V_2}\right)^{1/\beta}.
\end{equation}
If $\log(V_2/V_1)=o(\log V_2/\log_3 V_2)$, then
\begin{equation}\label{eq:moving}
 \frac{D_Q(V_1)}{D_Q(V_2)}
 =(1+o(1))\left(\frac{V_1}{V_2}\right)^{1/\beta}.
\end{equation}
In particular \eqref{eq:moving} allows $V_1/V_2\to0$. For ratios
bounded below by a positive constant the asymptotic follows
from \eqref{eq:regular} and the qualitative part of Lemma~\ref{lem:cal},
as in the dyadic setting of \cite[(39), (45)]{DW}.
\end{proposition}

\begin{proof}
Put $x=1/\Phi_Q(V)$, $Y=\log x=\exp D$ and $H=\log D$.
By \eqref{eq:cal}, $H=\ell/\beta+O(\log\ell)$. Lemma~\ref{lem:order}
applied with $y=Y$ shows that every maximizing pair for $\cP(x)$
satisfies
\[
 \sqrt{H/\log_2 H}\ll h\le m\ll
 \sqrt H\left(\frac{\log H}{\log_2 H}\right)^{2\delta}.
\]
Thus $m\le w$ and $h\ge\ell^{1/3}$ eventually. In the opposite direction
$w\le D^7$, so the restricted maximum in \eqref{eq:finite} is nonempty
and its domain suffices for $\cP(x)$.

For any pair in this domain no $p>w$ divides $m$.
By \eqref{eq:project} and Fourier expansion on $\mu_h$,
\[
 \log\frac{E_\xi(Y)}{E_\xi(w)}
 =\widetilde a_h\log\frac D{\log w}
 +\sum_{j=1}^{h-1}c_j(h)\log B_w(\xi^{3j})+o(1).
\]
Indeed, Mertens' theorem handles the zero frequency. For each nonzero
frequency $\nu=\xi^{3j}$ the contribution of primes beyond $Y$ to
$\sum\nu(p)/p$ is $o(1)$ uniformly by Siegel--Walfisz and partial
summation, since $m\le w\le\log Y$. The contribution of the pair
$j,h-j$ is real by conjugacy, with the self-paired term also real.
We may therefore take the real part of every prime sum. For each such
$\nu$ this gives
\[
 \Rea\sum_{w<p\le Y}\frac{\nu(p)}p
 =\log B_w(\nu)+O(1/w)+O((\log Y)^{-3}).
\]
The Euler logarithm at one is taken from the right. The linear prime
sum converges, $L(1,\nu)\ne0$ and higher powers beyond $w$ contribute
$O(1/w)$. The absolute coefficient bound preserves uniformity.
By \eqref{eq:ah},
\[
 \widetilde a_h\log\frac D{\log w}
 =\beta\log\frac D{\log w}-\frac{\pi^2\ell}{27h^2}
   +O\left(\frac{\log\ell}{h^2}+\frac{\ell}{h^4}\right).
\]
The error is $o(1)$ uniformly. Exponentiating and maximizing gives
$\cP(x)\sim D^\beta\cC(V)$. Equation~\eqref{eq:cal} proves
\eqref{eq:inverse}.

For the comparison write $x_i=1/\Phi_Q(V_i)$, $D_i=\log_2 x_i$,
$H_i=\log D_i$, and let $(m_i,\xi_i)$ maximize $\cP(x_i)$, with
$h_i=\ord(\xi_i^3)$. Monotonicity of the tail gives $H_1\le H_2$.
If $H_2\le H_1^2$, the order bounds give
$m_2\ll H_1(\log H_1)^{2\delta}\le D_1^7$ eventually, so the second
pair is admissible at the first endpoint. Apply \eqref{eq:ratio} with
$u=\log x_1$ and $v=\log x_2$. Its modulus condition holds since
$m_2\le D_1^7$, and the relative error is uniform even for unbounded
$D_2/D_1$. We obtain
\[
 \frac{\cP(x_2)}{\cP(x_1)}
 \le \frac{K_{\xi_2}(\log x_2)}{K_{\xi_2}(\log x_1)}
 =(1+o(1))(D_2/D_1)^{\widetilde a_{h_2}}
 \le(1+o(1))(D_2/D_1)^\beta .
\]
If $H_2>H_1^2$, then \eqref{eq:bounds} gives instead
\[
 \frac{\cP(x_2)}{\cP(x_1)}\left(\frac{D_1}{D_2}\right)^\beta
 \ll \left(\frac{H_1}{H_2}\right)^{1/4}
       \left(\frac{\log H_2}{\log_2 H_1}\right)^\delta=o(1),
\]
since $H_1<\sqrt{H_2}$. Together with \eqref{eq:cal} this proves
\eqref{eq:oneway}.

Under the additional hypothesis of \eqref{eq:moving}, \eqref{eq:cal}
gives $H_2-H_1=(\log(V_2/V_1))/\beta+O(\log H_2)
=o(H_2/\log_2 H_2)$ and $H_1\sim H_2$. The first pair is admissible
at the second endpoint. Its contribution gives
\[
 \frac{\cP(x_2)}{\cP(x_1)}
 \ge (1+o(1))(D_2/D_1)^{\widetilde a_{h_1}}
 =(1+o(1))(D_2/D_1)^\beta ,
\]
because $(\beta-\widetilde a_{h_1})(H_2-H_1)\ll(H_2-H_1)/h_1^2=o(1)$.
This proves \eqref{eq:moving}.
\end{proof}

\clearpage
\phantomsection

\end{document}